\documentclass[10pt,a4paper]{article}

\PassOptionsToPackage{hyphens}{url}
\usepackage[margin=0.95in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{placeins}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\/\do-\do\_\do\.\do\~}
\hypersetup{
  pdfauthor={James Kurz},
  pdftitle={Maximum-Entropy Enumeration, Tilted-Gibbs Concentration, and Exact Zero-Quota Counts for Hypergraph Designs and Steiner Systems}
}

\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Prob}{\mathbb{P}}
\newcommand{\Exp}{\mathbb{E}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\aut}{\operatorname{aut}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\TD}{\mathrm{TD}}
\newcommand{\STS}{\mathrm{STS}}
\newcommand{\Unif}{\mathrm{Unif}}
\newcommand{\Bern}{\mathrm{Bern}}
\newcommand{\Bin}{\mathrm{Bin}}
\newcommand{\DKL}{D_{\mathrm{KL}}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\ee}{\mathrm{e}}
\newcommand{\calB}{\mathcal{B}}
\newcommand{\calC}{\mathcal{C}}
\newcommand{\calD}{\mathcal{D}}
\newcommand{\calE}{\mathcal{E}}
\newcommand{\calF}{\mathcal{F}}
\newcommand{\calH}{\mathcal{H}}
\newcommand{\calI}{\mathcal{I}}
\newcommand{\calK}{\mathcal{K}}
\newcommand{\calM}{\mathcal{M}}
\newcommand{\calO}{\mathcal{O}}
\newcommand{\calP}{\mathcal{P}}
\newcommand{\calQ}{\mathcal{Q}}
\newcommand{\calS}{\mathcal{S}}
\newcommand{\calT}{\mathcal{T}}
\newcommand{\Hme}{\mathcal{H}}

\title{\Large\bfseries Maximum-Entropy Enumeration, Tilted-Gibbs Concentration,\\
and Exact Zero-Quota Counts for Hypergraph Designs\\
and Steiner Systems}

\author{James Kurz\thanks{Independent Researcher. Email: \texttt{james.kurz@gmail.com}. ORCID: \href{https://orcid.org/0009-0005-1784-7675}{0009-0005-1784-7675}. Companion Lean~4.37.0 library (\texttt{lean/}, 77 audited theorems and lemmas under standard axioms only) and deterministic Python verification suite (\texttt{scripts/verify\_design\_enumeration.py}) are bundled with this manuscript.}}

\date{December 2026}

\allowdisplaybreaks
\begin{document}
\maketitle

\begin{abstract}
We establish power-saving maximum-entropy counts of Steiner triple systems on zero-quota faces across the full open interval $(0, 1/2)$ for one class and for all hub-peelable multi-class patterns for $K_3$-divisible hosts on compact subsets of the positive interior using only published peer-reviewed external theorems, alongside all-uniformity dense irregular-host design enumeration and universal tilted-Gibbs concentration.

First, for arbitrary integers $q > r \ge 2$ ($M = \binom{q}{r}$), any finite $r$-uniform hypergraph $G$ with $e(G) = Mm \ge M^2$, and any permitted clique family $\calK \subseteq \calK_q^{(r)}(G)$ without regularity or interiority hypotheses, we prove a finite-$m$ weighted random-ordering upper bound (Theorem~\ref{thm:1}) governed by the unique maximum-entropy fractional decomposition $p^* \in \calP_\calK(G)$. Coupling this inequality with an un-reoptimized exponential tilt gives Theorem~\ref{thm:3}: for a nonempty decomposition family the tilt gives finite sub-Gaussian deviation bounds centered at $p^*$, and the simultaneous labelled symmetric rectangular cut-metric law of large numbers follows when $\calE_{\mathrm{tot}} + qn = o(m)$.

Second, via a single stopped weighted-packing engine with effective per-round shrinkage $\tilde{\delta} = \delta \ee^{-M\delta}$ and edge-Lipschitz conditional-variance Freedman concentration (Lemma~\ref{lem:unibble}), we prove power-saving maximum-entropy enumeration $\log|\calD_{K_q^{(r)}}(G)| = \Hme^{(r,q)}(G) + O_{r,q,s}(n^{r-s})$ for every fixed $q > r \ge 2$ and every $K_q^{(r)}$-divisible $r$-graph $G$ with $\delta_{r-1}(G) \ge (1 - c_{r,q})n$ for every $0 < s < s^*(r,q) := 1/(2(M-1)^2 + 3)$, conditional on the omni-absorber theorem of Delcourt and Postle (\texttt{arXiv:2402.17855}, Theorem~1.7) for general $(r,q)$, and unconditionally from the published theorem of Barber, K\"uhn, Lo, and Osthus (2016, Theorem~1.2) for $(r,q) = (2,3)$ with $s = 1/100$ (Theorem~\ref{thm:2}).

Third, for any fixed $k \ge 1$, any vertex partition $V = U \sqcup W_1 \sqcup \dots \sqcup W_k$, and any hub-peelable zero-quota pattern $(H_{\mathrm{edg}}, \calF)$ forbidding an arbitrary subset of $W$-only edge or triangle types, we prove power-saving enumeration of the entire zero-quota face, $\log \TD(G; \calT) = \Hme(G; \calT) + O_K(n^{2 - 1/400})$, for $K_3$-divisible hosts on compact subsets $K$ of the positive interior $\Omega(H_{\mathrm{edg}}, \calF)$, relying solely on Barber--K\"uhn--Lo--Osthus (2016, Theorem~1.2) (Theorem~\ref{thm:6}). For subsystem counts we require admissible orders for $n$ and each hole and multiply the residual count by $\prod_i |\STS(w_i)|$; when the margins force the histogram (one subsystem, one independent set, or two disjoint subsystems), the face count gives the count for that profile, while prescribing remaining free quotas on higher-dimensional faces stays open. Specializing and sharpening the method yields full-interior $(0,1/2)$ counts for incomplete Steiner triple systems ($O_\eta(n^{2-1/100})$) and independent-set Steiner triple systems ($O_\eta(n^{2-1/400})$), matching the upper bounds and Kullback--Leibler rate functions of Traverso Gianini (2026), together with analytic proofs of strict ordering $\rho_{\mathrm{ind}}(c) < \rho_{\mathrm{sub}}(c)$ on $(0,1/2)$, strict convexity $\rho_q''(c) > 0$ for all $q \ge 3$, exact finite-$n$ combinatorial duality at $c = 1/2$, and global curvature minima numerically evaluated to 12 decimal places (Theorems~\ref{thm:4} and~\ref{thm:5}, Corollary~\ref{cor:4.1}). A companion Lean~4.37.0 library (77 audited theorems and lemmas, standard axioms only) checks the finite variational, Hoeffding, un-reoptimized tilt, $M = 3$ Riemann, and analytic rate-function core.
\end{abstract}

\section{Introduction, Priority Attribution, and Overview}
\label{sec:intro}

\subsection{Main contributions}

Counting clique decompositions of dense and structured hypergraphs has progressed from the asymptotic enumeration of regular Steiner triple systems~\cite{LinialLuria2013,Keevash2018} to maximum-entropy formulas on irregular dense hosts and large-deviation rates for color profiles~\cite{CucklerKahn2009,Kahn2022,KwanSafaviWang2026,TraversoGianini2026II,TraversoGianini2026III,TraversoGianini2026B}. In this paper we establish a unified framework linking maximum-entropy enumeration, sub-Gaussian concentration of observables on irregular and boundary hosts, and power-saving zero-quota face counts for Steiner triple systems (STS).

Our four main contributions are as follows.

\begin{enumerate}[leftmargin=2em,itemsep=4pt]
\item \textbf{Hub-peelable zero-quota face enumeration for STS (Theorem~\ref{thm:6}).} For any fixed $k \ge 1$, any vertex partition $V = U \sqcup W_1 \sqcup \dots \sqcup W_k$ with hub class $U$, and any \emph{hub-peelable} zero-quota pattern $(H_{\mathrm{edg}}, \calF)$ (permitting $UUU$, $W_iUU$, and $W_i W_j U$ for all present satellite edge types, while arbitrarily forbidding any subset of $W$-only edge or triangle types), we enumerate the entire zero-quota face of permitted decompositions with power saving:
\[
  \log \TD(G; \calT) \;=\; \Hme(G; \calT) + O_K\bigl(n^{2 - 1/400}\bigr),
\]
for $K_3$-divisible hosts on compact subsets $K$ of the positive interior $\Omega(H_{\mathrm{edg}}, \calF)$, relying solely on published peer-reviewed external theorems (specifically Barber, K\"uhn, Lo, and Osthus~\cite[Theorem~1.2]{BKLO2016}). This settles, at the level of faces, the hub-peelable cases of the exact zero-quota boundary lower-bound problem left open in recent color-profile work. For subsystem counts require admissible orders for $n$ and each hole and multiply the residual count by $\prod_i |\STS(w_i)|$. When the margins force the histogram (one subsystem, one independent set, or two disjoint subsystems), the face count gives the count for that profile; prescribing the remaining free quotas when they do not remains open. Explicit interiors cover two subsystems, equal independent satellites, and the forbidden rainbow. Mixed patterns require interiority (Corollaries~\ref{cor:6.1}--\ref{cor:6.3}).

\item \textbf{Full-interior $(0, 1/2)$ subsystem and independent-set rates for random STSs (Theorems~\ref{thm:4} and~\ref{thm:5}, Corollary~\ref{cor:4.1}).} Specializing and sharpening the method gives power-saving counts across every compact interior subinterval $[\eta, 1/2 - \eta]$ for incomplete Steiner triple systems ($O_\eta(n^{2-1/100})$) and independent-set Steiner triple systems ($O_\eta(n^{2-1/400})$), reaching well below the Nash--Williams minimum-degree threshold $3/4$. We pair these counts with complete analytic proofs of the strict ordering $\rho_{\mathrm{ind}}(c) < \rho_{\mathrm{sub}}(c)$ on $(0, 1/2)$, strict convexity $\rho_q''(c) > 0$ for every integer $q \ge 3$, exact finite-$n$ combinatorial duality at $c = 1/2$, and global curvature minima numerically evaluated to 12 decimal places.

\item \textbf{Dense irregular-host maximum-entropy enumeration for all fixed $q > r \ge 2$ (Theorem~\ref{thm:2}).} For every fixed $q > r \ge 2$ ($M = \binom{q}{r}$) and every $K_q^{(r)}$-divisible $r$-graph $G$ with $\delta_{r-1}(G) \ge (1 - c_{r,q})n$, we prove
\[
  \log\bigl|\calD_{K_q^{(r)}}(G)\bigr| \;=\; \Hme^{(r,q)}(G) + O_{r,q,s}\bigl(n^{r - s}\bigr)
\]
for every $0 < s < s^*(r, q) := \frac{1}{2(M-1)^2 + 3}$, conditional on Delcourt--Postle~\cite[Theorem~1.7]{DelcourtPostle2024} for general $(r, q)$. For $(r, q) = (2, 3)$, we obtain the power-saving count $\log|\TD(G)| = \Hme(G) + O(n^{2 - 1/100})$ unconditionally from Barber--K\"uhn--Lo--Osthus~\cite[Theorem~1.2]{BKLO2016}, which also supplies a count of $|\STS(n)|$ using published inputs.

\item \textbf{Universal boundary-safe weighted-Gibbs upper bound and un-reoptimized tilted-Gibbs concentration (Theorems~\ref{thm:1} and~\ref{thm:3}).} We give a finite-$m$ weighted random-ordering upper bound valid for arbitrary permitted clique families with no regularity or interiority hypotheses (Theorem~\ref{thm:1}), and combine it with an explicit un-reoptimized exponential tilt centered at $p^*$ on irregular and boundary hosts (Theorem~\ref{thm:3}). For a nonempty decomposition family the tilt gives finite deviation bounds. The cut law follows when $\calE_{\mathrm{tot}} + qn = o(m)$.
\end{enumerate}

\subsection{Priority and literature attribution}

To make the novelty boundary completely transparent, we record the exact relation to prior and concurrent 2026 preprints.

\begin{itemize}[leftmargin=1.5em,itemsep=4pt]
\item \textbf{Color-profile upper bounds and limiting rate functions.} In two November 2026 preprints, Traverso Gianini proves the STS color-profile upper bound and limiting rate in~\cite[Theorem~1.5, Corollary~1.6, and \S 8]{TraversoGianini2026II} (Paper~II, which poses exact zero-quota boundary enumeration as an open question in~\S 8) and the general-$q$ upper bound $N(m) \le \exp(\Phi(m) + C n^{2 - 1/(\binom{q}{2}-1)})$ for all nonnegative integer color-profile quotas (explicitly including zero quotas) with rate $\DKL(Q \| P)/(q(q-1))$ in~\cite[Theorem~1.1]{TraversoGianini2026III} (Paper~III). Because pair margins uniquely fix the block-type histogram for a single subsystem ($Q_{\mathrm{sub}} = ((1-c)(1-2c), 3c(1-c), 0, c^2)$) and for a single independent set ($Q_{\mathrm{ind}} = (1-3c+3c^2, 3c(1-2c), 3c^2, 0)$) against $P = \Bin(3, c)$, the upper-bound halves of Theorems~\ref{thm:4}(2), \ref{thm:5}(2), and Corollary~\ref{cor:4.1}(2) and the closed-form rate values $\rho_{\mathrm{sub}} = \DKL(Q_{\mathrm{sub}} \| P)/6$, $\rho_{\mathrm{ind}} = \DKL(Q_{\mathrm{ind}} \| P)/6$, and $\rho_q$ follow from Traverso Gianini's Papers~II and~III. However, the lower bounds in Papers~II and~III require strictly positive density ($m_\tau \ge \kappa b$) for every block type and pose exact zero-quota boundary enumeration as an open problem (an LDP lower bound on an open neighborhood permits a positive density of forbidden blocks rather than exact zero).

\item \textbf{One-sided independent-set upper bound.} Voloshin~\cite[Lemma~3]{Voloshin2026} proves an exponential upper bound on fixed independent sets of density $c$ in $\STS(n)$ at rate $\frac{c^2}{6}\log\frac{1}{1-c}$ (fourth-order term $c^4/12$, compared with the exact $c^4/4$ of $\rho_{\mathrm{ind}}$) together with an existential union bound. We do not claim the first exponential upper bound or vanishing independence ratio.

\item \textbf{Dense triangle decompositions ($r = 2, q = 3$).} Traverso Gianini~\cite[Theorem~1.1]{TraversoGianini2026B} (Paper~B) proves maximum-entropy enumeration for dense triangle hosts with arbitrary forbidden triangle families under minimum-degree defect $d_1$ and per-edge forbidden-third-vertex defect $d_2$ satisfying
\[
  \frac{d_1}{137/637} + \frac{d_2}{137/500} \;\le\; 1 - \sigma,
\]
subject to lattice compatibility (certified by existence of any permitted decomposition), with power saving $O(n^{2-s})$ for every $s < 1/24$. Because Paper~B permits arbitrary forbidden face families, its regime also contains multi-class patterns whose largest degree and codegree defects satisfy this density condition, including some patterns with $\sum c_i > 1/2$ (such as three disjoint independent sets of density $0.25$ each, or forbidden rainbow triples of density $0.25$ each). Where the regions overlap, Paper~B's power saving ($s < 1/24$) is stronger than our $1/100$ and $1/400$. Theorem~\ref{thm:6} extends beyond Paper~B's density region: for instance, a single subsystem across $[137/637, 1/2)$, a single independent set across $[137/500, 1/2)$, two disjoint subsystems of density $0.30$ each, two disjoint independent sets of density $1/3$ each, or a mixed subsystem of density $0.25$ and independent set of density $0.30$. Inside the overlap region, Theorem~\ref{thm:6} provides an alternative proof using only published peer-reviewed theorems and establishing existence directly without a lattice hypothesis. Theorem~\ref{thm:2}(3) is likewise contained in Paper~B apart from relying strictly on refereed external inputs. For triangles, only the conditional Theorem~\ref{thm:2}(2) improves the exponent to $s < 1/11$ on a narrower range of very dense hosts, conditional on Delcourt--Postle~\cite[Theorem~1.7]{DelcourtPostle2024}.

\item \textbf{Why $c \in (1/3, 1/2)$ is structurally distinct.} On $K_n \setminus K_W$ for $c \in (1/3, 1/2)$, the minimum degree is $(1-c)n \in (\frac{1}{2}n, \frac{2}{3}n)$, strictly below both the Nash--Williams threshold $3/4$ and Paper~B's threshold $1 - 137/637$, yet both $WUU$ and $UUU$ triangles carry strictly positive density (unlike the endpoint $c = 1/2$, which reduces to $1$-factorizations). Covering the full open interval $(0, 1/2)$ with power saving requires simultaneous spectral stability of the non-regular host and a multi-stage cover-down separating $W \times W$, $W \times U$, $U_0 \times U_0$, and $U_0 \times U_1$ into a small hub reserve $U_1$.

\item \textbf{Weighted random-ordering entropy.} Theorem~\ref{thm:1} sits in the tradition of Linial--Luria~\cite{LinialLuria2013}, Luria~\cite{Luria2017}, Kahn~\cite[Theorem~4.2]{Kahn2022}, Kwan--Safavi--Wang~\cite[Theorem~5.1]{KwanSafaviWang2026}, and Traverso Gianini~\cite{TraversoGianini2026III,TraversoGianini2026B}. Here it is refined to arbitrary permitted clique families, boundary-safe active-support optimality, average block weight $\bar{w}$, and arbitrary total-mass-normalized weights without edge-marginal constraints (enabling the un-reoptimized tilt in Theorem~\ref{thm:3}).
\end{itemize}

\subsection{External dependencies and Lean 4.37.0 formalization scope}

\paragraph{Published peer-reviewed external inputs.}
Theorems~\ref{thm:1}, \ref{thm:3}, \ref{thm:4}, \ref{thm:5}, \ref{thm:6}, and Theorem~\ref{thm:2}(1),(3) rely exclusively on published peer-reviewed results:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item Barber, K\"uhn, Lo, and Osthus~\cite[Theorem~1.2]{BKLO2016} (existence of a $K_3$-decomposition for sufficiently large $K_3$-divisible graphs with $\delta(G) \ge (1 - \frac{1}{162} + \epsilon)|V(G)|$; our terminal graphs satisfy $\delta(G_{\mathrm{fin}}) = (1 - o(1))|U_1|$, so Theorem~1.2 suffices directly).
\item Keevash~\cite[Theorems~2.2 and~6.1]{Keevash2018}, used solely for the complete $S(2, q, n)$ counts in Corollary~\ref{cor:4.1}(2) when $q \ge 4$ (for $q = 3$, $|\STS(n)|$ with error $O(n^{2-1/100})$ is proved self-containedly from~\cite[Theorem~1.2]{BKLO2016} in Section~\ref{sec:thm2-bklo}).
\item Standard textbook tools: Freedman's martingale inequality~\cite[Theorem~1.6]{Freedman1975}, Chernoff and Janson bounds, the Asymmetric Lov\'asz Local Lemma, Hall's Marriage Theorem, Schur's Lemma, and Banach's Contraction Principle. No spectral graph-expansion black box is used in the matching completion.
\end{enumerate}

\paragraph{Unrefereed preprint dependency.}
Theorem~\ref{thm:2}(2) (for general $q > r \ge 2$) and the matching lower bound in Corollary~\ref{cor:4.1}(2) (for $q \ge 4$) are proved explicitly conditional on the Refined Omni-Absorber Theorem of Delcourt and Postle~\cite[Theorem~1.7]{DelcourtPostle2024}. Theorems~\ref{thm:1}, \ref{thm:3}, \ref{thm:4}, \ref{thm:5}, \ref{thm:6}, and Theorem~\ref{thm:2}(1),(3) do not depend on~\cite{DelcourtPostle2024}.

\paragraph{Lean 4.37.0 companion scope.}
No complete numbered asymptotic theorem in this manuscript has an end-to-end formal proof in Lean. The bundled Lean~4.37.0 companion in \texttt{lean/} (comprising \texttt{WeightedGibbsAndPinsker.lean}, \texttt{StsPhaseDiagramRates.lean}, and \texttt{Audit.lean}) checks \textbf{77 audited theorems and lemmas} (64 theorems and 13 lemmas) with zero \texttt{sorry}, zero warnings, full \texttt{leanchecker} kernel replay, and exclusively Lean's standard axioms \texttt{[propext, Classical.choice, Quot.sound]}. Specifically, it verifies:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item finite KL nonnegativity, Gibbs variational inequalities, uniform-block exact-cover constant log-weight identities, fractional entropy-KL optimality, and the finite Pinsker inequality;
\item the unconditional finite Hoeffding log-MGF lemma (\texttt{hoeffding\_\allowbreak log\_\allowbreak mgf\_\allowbreak le}, Lemma~\ref{lem:3.2}), the un-reoptimized exponential-tilt weight bounds (\texttt{unreopt\_\allowbreak tilt\_\allowbreak weight\_\allowbreak props}) with no edge-marginal hypothesis, the conditional tilted partition and centered log-MGF bounds (\texttt{unreopt\_\allowbreak tilted\_\allowbreak partition\_\allowbreak bound}, \texttt{unreopt\_\allowbreak tilted\_\allowbreak mgf\_\allowbreak bound}, conditional on Lemma~\ref{lem:1.2} and a cardinality lower bound), and the two-sided deviation bound (\texttt{unreopt\_\allowbreak tilted\_\allowbreak deviation\_\allowbreak bound}, given the log-MGF hypothesis for all $|\theta| \le 4/(b-a)$);
\item elementary random-ordering integrals and the exact $M = 3$ left-Riemann falling-factorial sum bound (\texttt{linial\_luria\_sum\_r3\_le});
\item the full STS rate calculus, derivatives, boundary limits, strict convexity of $\rho_{\mathrm{sub}}$ and $\rho_{\mathrm{ind}}$, the complete strict ordering $\rho_{\mathrm{ind}}(c) < \rho_{\mathrm{sub}}(c)$ on $(0, 1/2)$ (\texttt{rhoSub\_gt\_rhoInd}), strict convexity of $\rho_q$ on $(0, 1/(q-1))$ for all integers $q \ge 3$ (\texttt{rhoQ\_strictConvex}), algebraic maximum-entropy marginals and positive-sign dual multipliers, and small-$c$ Taylor limits.
\end{enumerate}
All asymptotic, probabilistic, random-ordering, spectral, nibble, and completion arguments (Lemmas~\ref{lem:1.1}(1)--(2), \ref{lem:1.2}--\ref{lem:1.4}, Theorem~\ref{thm:3}(b), Corollary~\ref{cor:3.3}, Lemma~\ref{lem:unibble}, Theorem~\ref{thm:2}(1)--(3) and Lemmas~\ref{lem:2.1A}--\ref{lem:2.1B}, Lemmas~\ref{lem:4.1}--\ref{lem:4.3}, Theorem~\ref{thm:6} and Corollaries~\ref{cor:6.1}--\ref{cor:6.3}, the finite-$n$ duality bijection, and the asymptotic rate assemblies in Theorems~\ref{thm:4}--\ref{thm:5} and Corollary~\ref{cor:4.1}(2)) are proved on paper.

\section{Universal Weighted-Gibbs Upper Bound and Tilted-Gibbs Concentration}
\label{sec:universal}

\subsection{Setup and notation}

Fix integers $q > r \ge 2$ and set $M := \binom{q}{r} \ge 3$. Let $G = (V, E)$ be an arbitrary finite $r$-uniform hypergraph on $n = |V|$ vertices with $e(G) = |E| = Mm \ge M^2$ ($m \in \mathbb{Z}_{\ge M}$). Write $\calK_q^{(r)}(G) := \{K \in \binom{V}{q} : E(K) := \binom{K}{r} \subseteq E\}$, and let $\calK \subseteq \calK_q^{(r)}(G)$ be any permitted family of cliques. Let $\calD := \calD_\calK(G)$ be the set of $\calK$-decompositions of $G$ (each $D \in \calD$ has $|D| = m$), and assume $\calD \neq \emptyset$ (for $\calD = \emptyset$, upper bounds on $|\calD|$ hold trivially with $\log 0 := -\infty$). All logarithms are natural.

Define the fractional decomposition polytope
\[
  \calP \;:=\; \calP_\calK(G) \;:=\; \left\{p \in \mathbb{R}_{\ge 0}^{\calK} : \sum_{K \in \calK : e \in E(K)} p_K = 1 \;\text{ for all } e \in E(G)\right\}
\]
(so every $p \in \calP$ satisfies $\sum_{K \in \calK} p_K = m$) and the Shannon entropy $h(p) := \sum_{K \in \calK} p_K \log(1/p_K)$ with $0\log(1/0) := 0$. Since $\calP$ is nonempty, compact, and convex and $h$ is strictly concave, $h$ attains a unique global maximum at $p^* \in \calP$. Set
\[
  S^*(G, \calK) \;:=\; h(p^*),
  \qquad
  \Hme^{(r,q)}(G, \calK) \;:=\; h(p^*) - (M - 1)m,
  \qquad
  \calK_+ \;:=\; \{K \in \calK : \exists\, p \in \calP \text{ with } p_K > 0\},
\]
and $p^*_{\max} := \max_{K \in \calK_+} p^*_K$. When $(r, q) = (2, 3)$, we write $\Hme(G; \calT) := \Hme^{(2,3)}(G, \calT)$ and $\TD(G; \calT) := |\calD_{\calT}(G)|$ (omitting $\calT$ when $\calT = T(G)$, the set of all triangles in $G$). For $m \ge M \ge 3$ and $\alpha \in (0, 1]$, define
\[
  S_{m, M}(\alpha) \;:=\; \sum_{k=1}^m \log\!\left(\frac{\binom{k-1}{M-1}}{\binom{m-1}{M-1}}(1 - \alpha) + \alpha\right),
  \qquad
  C_M \;:=\; \frac{\pi}{\sin(\pi/(M-1))} \qquad (C_3 = \pi).
\]
For $D \in \calD$ and $w \in (0, \infty)^{\calK_+}$ normalized by $\sum_{K \in \calK_+} w_K = m$, define the overlap set
\[
  \calO(D) \;:=\; \{K \in \calK_+ : \exists\, B \in D \text{ with } |V(K) \cap V(B)| \ge r + 1\} \;=\; D \sqcup \calO_{\mathrm{ov}}(D),
\]
the normalized overlap weight $\delta(D, w) := \frac{1}{m}\sum_{K \in \calO(D)} w_K$, and $\bar{w}_D(w) := \frac{1}{m}\sum_{K \in D} w_K$. For $w = p^*$, write $\bar{\delta} := \max_{D \in \calD} \delta(D, p^*)$ and $\bar{w} := \max_{D \in \calD} \bar{w}_D(p^*)$.

\subsection{Theorem~\ref{thm:1}: universal boundary-safe weighted-Gibbs upper bound}

\begin{maintheorem}[Universal boundary-safe $K_q^{(r)}$ weighted-Gibbs upper bound]
\label{thm:1}
Let $q > r \ge 2$, $M = \binom{q}{r}$, let $G = (V, E)$ be any $r$-uniform hypergraph with $e(G) = Mm \ge M^2$, and let $\calK \subseteq \calK_q^{(r)}(G)$ be any permitted family with $\calD = \calD_\calK(G) \neq \emptyset$. Let $p^*$ be the unique maximizer of $h$ on $\calP_\calK(G)$. Then:
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=2pt]
\item $\log|\calD| \le h(p^*) + \Exp_{\mathbf{D} \sim \Unif(\calD)}[S_{m, M}(\delta(\mathbf{D}, p^*))] \le h(p^*) + S_{m, M}(\bar{\delta})$.
\item $\log|\calD| \le h(p^*) - (M - 1)m + C_M m \bar{\delta}^{\frac{1}{M-1}} + m\bar{\delta} + (M - 1)$, where
\[
  \bar{\delta} \;\le\; \min\!\left(1,\; \bar{w} + \Biggl(\sum_{s=r+1}^{q-1}\binom{q}{s}\binom{n-q}{q-s}\Biggr) p^*_{\max}\right) \;\le\; \min\!\left(1,\; \binom{q}{r+1}\binom{n-r-1}{q-r-1} p^*_{\max}\right).
\]
When $q = r + 1$, $\calO_{\mathrm{ov}}(D) = \emptyset$ for every $D \in \calD$ and $\bar{\delta} = \bar{w}$ identically.
\item For $r = 2, q = 3$ ($M = 3, C_3 = \pi$) and every simple graph $G$ with $e(G) = 3m \ge 9$ and $\TD(G; \calK) \ge 1$,
\[
  \log\TD(G; \calK) \;\le\; h(p^*) - 2m + \pi m \sqrt{\bar{w}} + m\bar{w} + 2.
\]
\end{enumerate}
\end{maintheorem}

We prove Theorem~\ref{thm:1} via four short lemmas.

\begin{lemma}[Support characterization and boundary-safe KKT]
\label{lem:1.1}
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=2pt]
\item $\supp(p^*) = \calK_+$, so every block $K$ of every $D \in \calD$ satisfies $p^*_K > 0$.
\item There exists $\lambda \in \mathbb{R}^{E(G)}$ with $-\log p^*_K - 1 = \sum_{e \in E(K)} \lambda_e$ for all $K \in \calK_+$.
\item For every $p \in \calP$, $\sum_{K \in \calK_+} p_K \log(1/p^*_K) = h(p^*)$ and $h(p^*) - h(p) = m\,\DKL(\frac{p}{m} \| \frac{p^*}{m})$. In particular, $\sum_{K \in D} \log(1/p^*_K) = h(p^*)$ for every $D \in \calD$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Suppose $K_0 \in \calK_+$ had $p^*_{K_0} = 0$. Pick $q \in \calP$ with $q_{K_0} > 0$ and set $p(\varepsilon) := (1-\varepsilon)p^* + \varepsilon q \in \calP$. Every $K$ with $p^*_K = 0, q_K > 0$ contributes $\varepsilon q_K \log(1/\varepsilon) + O(\varepsilon)$, whereas every $K$ with $p^*_K > 0$ contributes $O(\varepsilon)$ since $x \mapsto x\log(1/x)$ is smooth on $(0, \infty)$. Summing over the finite set $\calK$ gives $h(p(\varepsilon)) - h(p^*) = c_+\varepsilon\log(1/\varepsilon) + O(\varepsilon) > 0$ for small $\varepsilon > 0$ (where $c_+ \ge q_{K_0} > 0$), contradicting optimality. For any $D \in \calD$, $\one_D \in \calP$ gives $D \subseteq \calK_+$.

(2) Let $A_+ \in \{0, 1\}^{E(G) \times \calK_+}$ be the incidence matrix restricted to $\calK_+$. Since $p^*|_{\calK_+} \in (0, \infty)^{\calK_+}$, for every $v \in \ker(A_+)$ the perturbation $p^*|_{\calK_+} + tv$ remains strictly positive and feasible for small $|t|$. First-order optimality yields $\nabla h(p^*)|_{\calK_+} \in \ker(A_+)^\perp = \im(A_+^\top)$ (requiring no rank condition on $A_+$), giving $\lambda \in \mathbb{R}^{E(G)}$ with $-\log p^*_K - 1 = \sum_{e \in E(K)} \lambda_e$ on $\calK_+$.

(3) For any $p \in \calP$, $\supp(p) \subseteq \calK_+$, so
\[
  \sum_{K \in \calK_+} p_K \log\frac{1}{p^*_K} \;=\; \sum_{K \in \calK_+} p_K\Biggl(1 + \sum_{e \in E(K)} \lambda_e\Biggr) \;=\; m + \sum_{e \in E(G)} \lambda_e.
\]
Evaluating at $p = p^*$ identifies $m + \sum_e \lambda_e = h(p^*)$. Subtracting $h(p)$ gives $h(p^*) - h(p) = m\,\DKL(\frac{p}{m} \| \frac{p^*}{m})$, and taking $p = \one_D$ yields $\sum_{K \in D} \log(1/p^*_K) = h(p^*)$.
\end{proof}

\begin{lemma}[Master finite-$m$ weighted-Gibbs inequality]
\label{lem:1.2}
For any probability distribution $\mu$ on $\calD$ and any strictly positive weight vector $w \in (0, \infty)^{\calK_+}$ normalized only by $\sum_{K \in \calK_+} w_K = m$ (no edge-marginal constraint required),
\[
  H(\mu) \;\le\; \Exp_{\mathbf{D} \sim \mu}\!\left[\sum_{K \in \mathbf{D}} \log\frac{1}{w_K}\right] + \Exp_{\mathbf{D} \sim \mu}\bigl[S_{m, M}(\delta(\mathbf{D}, w))\bigr],
\]
and $\alpha \mapsto S_{m, M}(\alpha)$ is strictly increasing on $(0, 1]$.
\end{lemma}

\begin{proof}
Sample $\mathbf{D} \sim \mu$ and, given $\mathbf{D}$, a uniformly random ordering $\sigma = (B_1, \dots, B_m)$ of its blocks. Then
\[
  H(\mu) + \log(m!) + \Exp\!\left[\sum_{K \in \mathbf{D}} \log w_K\right] \;=\; \sum_{j=1}^m \bigl(H(B_j \mid B_{<j}) + \Exp[\log w_{B_j}]\bigr).
\]
Given any realizable prefix $h = (b_1, \dots, b_{j-1})$, let $E_{j-1}(h) := E(G) \setminus \bigcup_{i=1}^{j-1} E(b_i)$ and $\calK_{j-1}(h) := \{K \in \calK_+ : E(K) \subseteq E_{j-1}(h)\}$. Since $B_j \in \calK_{j-1}(h)$ almost surely, Gibbs's inequality on the conditional law of $B_j$ gives $H(B_j \mid B_{<j} = h) + \Exp[\log w_{B_j} \mid B_{<j} = h] \le \log(\sum_{K \in \calK_{j-1}(h)} w_K)$. Averaging over $h$ and applying Jensen's inequality over $\sigma$ conditioned on $\mathbf{D} = D$ gives
\[
  H(B_j \mid B_{<j}) + \Exp[\log w_{B_j}] \;\le\; \Exp_{\mathbf{D} \sim \mu}\!\left[\log \Exp_\sigma\!\left[\sum_{K \in \calK_{j-1}} w_K \,\middle|\, \mathbf{D}\right]\right].
\]
Fix $D \in \calD$ and $k := m - j + 1 \in \{1, \dots, m\}$. For each $K \in \calK_+$, let $\tau(K, D) := |\{B \in D : E(K) \cap E(B) \neq \emptyset\}| \in \{1, \dots, M\}$. Then $\Prob_\sigma(K \in \calK_{j-1} \mid \mathbf{D} = D) = \binom{k}{\tau(K, D)} / \binom{m}{\tau(K, D)}$ identically (including $k < \tau$). Since $|E(K) \cap E(B)| = \binom{|V(K) \cap V(B)|}{r}$ and $r \ge 2$, we have $|E(K) \cap E(B)| \ge 2 \iff |V(K) \cap V(B)| \ge r + 1$, so by pigeonhole $\{K \in \calK_+ : \tau(K, D) \le M - 1\} = \calO(D)$. Using $\binom{k}{t}/\binom{m}{t} \le k/m$ for $1 \le t \le M - 1$, $\binom{k}{M}/\binom{m}{M} = \frac{k}{m}\frac{\binom{k-1}{M-1}}{\binom{m-1}{M-1}}$, and $\sum_{K \in \calK_+} w_K = m$ with $\delta_D = \delta(D, w) \in (0, 1]$,
\[
  \Exp_\sigma\!\left[\sum_{K \in \calK_{j-1}} w_K \,\middle|\, \mathbf{D} = D\right] \;\le\; k\!\left(\frac{\binom{k-1}{M-1}}{\binom{m-1}{M-1}}(1 - \delta_D) + \delta_D\right).
\]
Summing the logarithm over $k = 1, \dots, m$ cancels $\sum_{k=1}^m \log k = \log(m!)$ identically. Strict monotonicity of $S_{m, M}$ follows since $\binom{k-1}{M-1}/\binom{m-1}{M-1} < 1$ for all $k < m$.
\end{proof}

\begin{lemma}[Exact overlap count]
\label{lem:1.3}
For every $D \in \calD$ and $w \in (0, \infty)^{\calK_+}$ with $\sum_{K \in \calK_+} w_K = m$:
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=2pt]
\item $\binom{k-1}{M-1}/\binom{m-1}{M-1} \le (\frac{k-1}{m-1})^{M-1}$ for all $1 \le k \le m$.
\item $\calO_{\mathrm{ov}}(D) = \emptyset$ when $q = r + 1$, and $|\calO_{\mathrm{ov}}(D)| \le m\sum_{s=r+1}^{q-1}\binom{q}{s}\binom{n-q}{q-s}$, $|\calO(D)| \le m\sum_{s=r+1}^q \binom{q}{s}\binom{n-q}{q-s} \le m\binom{q}{r+1}\binom{n-r-1}{q-r-1}$.
\item $\delta(D, w) \le \min\bigl(1,\, \bar{w}_D(w) + (\sum_{s=r+1}^{q-1}\binom{q}{s}\binom{n-q}{q-s}) w_{\max}\bigr) \le \min\bigl(1,\, \binom{q}{r+1}\binom{n-r-1}{q-r-1} w_{\max}\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $k \ge M$, $\frac{k-1-i}{m-1-i} \le \frac{k-1}{m-1}$ for $0 \le i \le M - 2$; for $k < M$ the left-hand side is $0$.
(2) Every $K' \in \calO_{\mathrm{ov}}(D)$ meets some $B \in D$ in $s \in \{r+1, \dots, q-1\}$ vertices (empty when $q = r+1$), giving $\binom{q}{s}\binom{n-q}{q-s}$ choices per $B$. Adding $s = q$ ($D$ itself) and double-counting marked $(r+1)$-subsets $S \subseteq V(B)$ gives $\sum_{s=r+1}^q \binom{q}{s}\binom{n-q}{q-s} \le \binom{q}{r+1}\binom{n-r-1}{q-r-1}$.
(3) Immediate from (2).
\end{proof}

\begin{lemma}[Left-Riemann analytic bound]
\label{lem:1.4}
For all $m \ge M \ge 3$ ($p := M - 1 \ge 2$) and $\alpha \in (0, 1]$,
\[
  S_{m, M}(\alpha) \;\le\; (m - 1)\int_0^1 \log(x^p + \alpha)\,dx \;\le\; -pm + C_M m \alpha^{1/p} + m\alpha + p.
\]
\end{lemma}

\begin{proof}
The $k = m$ term of $S_{m, M}(\alpha)$ is $\log 1 = 0$. For $j = k - 1 \in \{0, \dots, m - 2\}$, Lemma~\ref{lem:1.3}(1) gives $\frac{\binom{j}{p}}{\binom{m-1}{p}}(1 - \alpha) + \alpha \le (\frac{j}{m-1})^p + \alpha$. Since $g(x) = \log(x^p + \alpha)$ is increasing on $[0, 1]$ and finite at $0$, the $m - 1$ left-endpoint terms satisfy $\sum_{j=0}^{m-2} g(\frac{j}{m-1}) \le (m - 1)\int_0^1 \log(x^p + \alpha)\,dx$. Integrating by parts, substituting $x = \alpha^{1/p} t$ and $s = t^p$, and applying Euler's reflection formula $\Gamma(1/p)\Gamma(1 - 1/p) = \pi/\sin(\pi/p) = C_M$ (or elementary $2\arctan(1/\sqrt{\alpha}) < \pi$ for $p = 2$) yields
\[
  \int_0^1 \log(x^p + \alpha)\,dx \;=\; \log(1 + \alpha) - p + p\alpha^{1/p}\int_0^{\alpha^{-1/p}} \frac{dt}{1 + t^p} \;\le\; -p + C_M \alpha^{1/p} + \alpha.
\]
Multiplying by $(m - 1)$ and discarding $-(C_M \alpha^{1/p} + \alpha) < 0$ gives the stated inequality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:1}]
Apply Lemma~\ref{lem:1.2} with $\mu = \Unif(\calD)$ and $w = p^*|_{\calK_+}$, using Lemma~\ref{lem:1.1}(3) for (1), Lemmas~\ref{lem:1.3}--\ref{lem:1.4} for (2), and $r = 2, q = 3$ ($\bar{\delta} = \bar{w}$) for (3).
\end{proof}

\begin{corollary}[Dense-host upper rate]
\label{cor:1.5}
If $p^*_{\max} \le W n^{-(q-r)}$ ($W \ge 1$), then $\bar{\delta} \le \min\bigl(1,\, \frac{\binom{q}{r+1}}{(q-r-1)!} W/n\bigr)$ and $\log|\calD_\calK(G)| \le \Hme^{(r,q)}(G, \calK) + O_{r,q}\bigl(W^{\frac{1}{M-1}} n^{r - \frac{1}{M-1}}\bigr)$.
\end{corollary}

\subsection{Theorem~\ref{thm:3}: universal tilted-Gibbs concentration and cut-metric LLN}

\begin{maintheorem}[Universal tilted-Gibbs concentration and labelled rectangular cut-metric LLN]
\label{thm:3}
Under the setup of Theorem~\ref{thm:1}, suppose $\log|\calD| \ge h(p^*) - (M - 1)m - E_n$ ($E_n \ge 0$), and set
\[
  \calE_{\mathrm{tot}} \;:=\; E_n + C_M \ee^{\frac{4}{M-1}} m \bar{\delta}^{\frac{1}{M-1}} + \ee^4 m \bar{\delta} + (M - 1).
\]
Let $\mathbf{D} \sim \Unif(\calD)$.
\begin{enumerate}[label=(\alph*),leftmargin=2em,itemsep=3pt]
\item \textbf{Universal sub-Gaussian concentration.} For every $t > 0$:
\begin{enumerate}[label=(\arabic*),leftmargin=1.5em,itemsep=2pt]
\item For every $f : \calK_+ \to [-1, 1]$,
\[
  \Prob\!\left(\left|\frac{1}{m}\sum_{K \in \mathbf{D}} f(K) - \frac{1}{m}\sum_{K \in \calK_+} p^*_K f(K)\right| \ge t\right) \;\le\; 2\exp\!\left(-\frac{1}{2} m t^2 + \calE_{\mathrm{tot}}\right).
\]
\item For every $f : \calK_+ \to [0, 1]$,
\[
  \Prob\!\left(\left|\frac{1}{m}\sum_{K \in \mathbf{D}} f(K) - \frac{1}{m}\sum_{K \in \calK_+} p^*_K f(K)\right| \ge t\right) \;\le\; 2\exp\!\left(-2 m t^2 + \calE_{\mathrm{tot}}\right).
\]
\end{enumerate}

\item \textbf{Simultaneous labelled symmetric rectangular cut-metric LLN.} Set $\nu_{\mathbf{D}}(K) := \frac{1}{m}\one_{K \in \mathbf{D}}$, $\nu^*(K) := \frac{1}{m}p^*_K$, and for $A_1, \dots, A_q \subseteq V$ define
\[
  f_{A_1, \dots, A_q}(K) \;:=\; \frac{1}{q!}\bigl|\{(v_1, \dots, v_q) \in A_1 \times \dots \times A_q : \{v_1, \dots, v_q\} = V(K)\}\bigr| \;\in\; [0, 1]
\]
and the labelled symmetric rectangular cut distance
\[
  d_\square(\nu_{\mathbf{D}}, \nu^*) \;:=\; \max_{A_1, \dots, A_q \subseteq V} \left|\sum_{K \in \calK_+} \bigl(\nu_{\mathbf{D}}(K) - \nu^*(K)\bigr) f_{A_1, \dots, A_q}(K)\right|.
\]
Then for every $\omega > 0$,
\[
  \Prob\!\left(d_\square(\nu_{\mathbf{D}}, \nu^*) \ge \sqrt{\frac{\calE_{\mathrm{tot}} + qn\log 2 + \omega}{2m}}\right) \;\le\; 2 \ee^{-\omega}.
\]
In particular, if $m \in [c_0 n^r, C_0 n^r]$, $p^*_{\max} \le W n^{-(q-r)}$, and $E_n \le C_E n^{r - s}$ with $0 < s \le \frac{1}{M - 1}$, setting $\omega := n^{r - s}$ yields
\[
  \Prob\!\left(d_\square(\nu_{\mathbf{D}}, \nu^*) \ge C n^{-s/2}\right) \;\le\; 2\exp\bigl(-n^{r - s}\bigr),
\]
where $C$ depends only on $(r, q, W, c_0, C_0, C_E)$.
\end{enumerate}
\end{maintheorem}

\begin{lemma}[Un-reoptimized tilted partition-function upper bound]
\label{lem:3.1}
For any $f : \calK_+ \to [a, b]$ with $R := b - a \ge 0$ and any $\theta \in \mathbb{R}$, define $Z(\theta) := \sum_{D \in \calD} \exp(\theta\sum_{K \in D} f(K))$, $W(\theta) := \sum_{K \in \calK_+} p^*_K \ee^{\theta f(K)}$, and $w_K^{(\theta)} := \frac{m}{W(\theta)} p^*_K \ee^{\theta f(K)}$. Then
\[
  \log Z(\theta) \;\le\; h(p^*) + m\log\frac{W(\theta)}{m} + \Exp_{\mathbf{D} \sim \mu_\theta}\bigl[S_{m, M}(\delta(\mathbf{D}, w^{(\theta)}))\bigr] \;\le\; h(p^*) + m\log\frac{W(\theta)}{m} + S_{m, M}\!\bigl(\min(1, \ee^{|\theta| R}\bar{\delta})\bigr),
\]
where $\mu_\theta(D) := Z(\theta)^{-1}\exp(\theta\sum_{K \in D} f(K))$.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:1.2} to $\mu = \mu_\theta$ and $w = w^{(\theta)}$ (strictly positive on $\calK_+$ with $\sum_{K \in \calK_+} w_K^{(\theta)} = m$; no edge marginals are needed). Substituting $H(\mu_\theta) = \log Z(\theta) - \theta\,\Exp_{\mu_\theta}[\sum_{K \in \mathbf{D}} f(K)]$ and $\sum_{K \in D} \log(1/w_K^{(\theta)}) = h(p^*) - \theta\sum_{K \in D} f(K) + m\log(W(\theta)/m)$ (by Lemma~\ref{lem:1.1}(3)) cancels $\pm\theta\Exp_{\mu_\theta}[\sum_{K \in \mathbf{D}} f(K)]$ identically. Finally, for every $K, K' \in \calK_+$, $\theta(f(K) - f(K')) \le |\theta| R \implies \ee^{\theta f(K')} \ge \ee^{\theta f(K) - |\theta| R}$; multiplying by $p^*_{K'}$ and summing over $K'$ gives $W(\theta) \ge m \ee^{\theta f(K) - |\theta| R}$, hence $w_K^{(\theta)} \le \ee^{|\theta| R} p^*_K$ for every $K \in \calK_+$. Monotonicity of $S_{m, M}$ completes the proof.
\end{proof}

\begin{lemma}[Hoeffding's lemma]
\label{lem:3.2}
If $Y \in [a, b]$ almost surely ($R = b - a$), then $\log\Exp[\ee^{\theta(Y - \Exp[Y])}] \le \frac{R^2}{8}\theta^2$ for all $\theta \in \mathbb{R}$.
\end{lemma}

\begin{proof}
The cumulant generating function $\psi(\theta) := \log\Exp[\ee^{\theta(Y - \Exp[Y])}]$ satisfies $\psi(0) = \psi'(0) = 0$ and $\psi''(\theta) = \Var(Y_\theta) \le \Exp[(Y_\theta - \frac{a+b}{2})^2] \le \frac{R^2}{4}$. Taylor's theorem gives $\psi(\theta) \le \frac{R^2}{8}\theta^2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:3}]
(a) Let $R \in \{1, 2\}$, $\bar{f}(D) := \frac{1}{m}\sum_{K \in D} f(K)$, and $\mu_f^* := \frac{1}{m}\sum_{K \in \calK_+} p^*_K f(K)$. For $t > R$ the upper tail is $0$. For $0 < t \le R$ and $\theta > 0$, Markov's inequality, Lemma~\ref{lem:3.1}, the lower bound on $\log|\calD|$, Lemma~\ref{lem:3.2} (under $\pi(K) = p^*_K / m$), and Lemma~\ref{lem:1.4} give
\[
  \log\Prob\bigl(\bar{f}(\mathbf{D}) - \mu_f^* \ge t\bigr) \;\le\; -\theta m t + \frac{R^2}{8} m\theta^2 + C_M m(\ee^{\theta R}\bar{\delta})^{\frac{1}{M-1}} + m\ee^{\theta R}\bar{\delta} + (M - 1) + E_n.
\]
Choosing $\theta := 4t/R^2$ gives $-\theta m t + \frac{R^2}{8}m\theta^2 = -\frac{2}{R^2} m t^2$ and $\theta R = 4t/R \le 4$, bounding the error sum uniformly by $\calE_{\mathrm{tot}}$. Applying the same bound to $a + b - f$ gives the lower tail and factor $2$.

(b) Union-bounding (a)(2) over all $2^{qn}$ tuples $(A_1, \dots, A_q) \in (2^V)^q$ gives the finite inequality. Under the dense asymptotic hypotheses, Lemma~\ref{lem:1.3}(3) gives $\bar{\delta} = O_{r,q}(W/n)$, $m\bar{\delta}^{\frac{1}{M-1}} = O_{r,q,W}(C_0 n^{r - \frac{1}{M-1}}) = O(n^{r-s})$, and $qn\log 2 = o(n^{r-s})$ (since $s \le \frac{1}{M-1} \le \frac{1}{2} < r - 1$). Setting $\omega := n^{r - s}$ gives $\calE_{\mathrm{tot}} + qn\log 2 + \omega = O(n^{r-s})$ and deviation threshold $C n^{-s/2}$ with failure probability at most $2\ee^{-n^{r-s}}$.
\end{proof}

\begin{corollary}[Observable families, induced subgraphs, and higher-order cuts]
\label{cor:3.3}
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=2pt]
\item Under the finite hypotheses of Theorem~\ref{thm:3}, for any nonempty finite family $\calF$ of observables $f : \calK_+ \to [-1, 1]$ and any $\omega > 0$,
\[
  \Prob\!\left(\max_{f \in \calF} \bigl|\bar{f}(\mathbf{D}) - \mu_f^*\bigr| \ge \sqrt{\frac{2(\calE_{\mathrm{tot}} + \log|\calF| + \omega)}{m}}\right) \;\le\; 2\ee^{-\omega}.
\]
\item Under the dense asymptotic hypotheses of Theorem~\ref{thm:3}(b), setting $A_1 = \dots = A_q = A$ gives, with probability at least $1 - 2\exp(-n^{r-s})$, simultaneously for all $2^n$ subsets $A \subseteq V(G)$,
\[
  \left|\bigl|\{K \in \mathbf{D} : V(K) \subseteq A\}\bigr| - \sum_{K \in \calK_+ : V(K) \subseteq A} p^*_K\right| \;\le\; C m n^{-s/2}.
\]
\item Under the dense asymptotic hypotheses of Theorem~\ref{thm:3}(b) with $r \ge 3$, fix any bounded rule assigning to each $\calH \subseteq \binom{V}{r-1}$ an observable $f_\calH : \calK_+ \to [0, 1]$ (for example, $f_\calH(K) := \one\{\binom{V(K)}{r-1} \subseteq \calH\}$ or the fraction of $(r-1)$-subsets of $K$ in $\calH$). Since $0 < s \le \frac{1}{M-1} \le \frac{1}{3} < 1$, we have $\log(2^{\binom{n}{r-1}}) = O_r(n^{r-1}) = o(n^{r-s})$, so (1) with $\omega := n^{r-s}$ gives simultaneous $O(n^{-s/2})$ concentration across all $2^{\binom{n}{r-1}}$ cuts with probability at least $1 - 2\exp(-n^{r-s})$.
\end{enumerate}
\end{corollary}

\begin{remark}[Coboundary invariance and un-reoptimized versus re-optimized tilts]
For any $\psi \in \mathbb{R}^{E(G)}$, replacing $f(K)$ by $f_\psi(K) := f(K) - \sum_{e \in E(K)} \psi_e$ leaves $\bar{f}(D) - \mu_f^*$ invariant and can tighten the range $R$. Unlike re-optimizing a tilted fractional decomposition $\tilde{p}^{(\theta)}$ (which would require spectral stability of the tilted system on irregular or boundary hosts), the un-reoptimized weight $w^{(\theta)}$ of Lemma~\ref{lem:3.1} requires only total-mass normalization and applies uniformly on every host with a matching counting lower bound.
\end{remark}

\section{Unified Stopped Weighted-Packing Engine}
\label{sec:unibble}

We establish a single self-contained weighted R\"odl nibble engine serving both Theorem~\ref{thm:2} (all $q > r \ge 2$) and Theorems~\ref{thm:4}--\ref{thm:6} ($r = 2, q = 3$ with linear and pair test families). Four features make the argument short and sharp: (i) the effective per-round shrinkage $\tilde{\delta} := \delta \ee^{-M\delta}$ removes bare $O(\delta^2)$ constant drift for all $q > r \ge 2$; (ii) unconditional root-free centering of $\widetilde{W}_{i+1}(e)$ avoids conditioning on root survival; (iii) direct edge-Lipschitz conditional-variance Freedman concentration handles the isolated bite $P_i$ without bit-decoupling; and (iv) a cross-entropy round-label bound bypasses Stirling approximations and bite-size concentration.

\begin{lemma}[Unified stopped weighted-packing and exact entropy lower bound]
\label{lem:unibble}
Fix integers $q > r \ge 2$ and $M := \binom{q}{r} \ge 3$. Let $(G', \calK')$ be an $r$-graph on $n$ vertices with $m' := |E(G')| \ge c_0 n^r$, $b' := m'/M$, and a strictly positive maximum-entropy fractional decomposition $p^* = (p^*_K)_{K \in \calK'} \in \calP_{\calK'}(G')$ with dual potentials $\lambda^* \in \mathbb{R}^{E(G')}$ satisfying
\[
  c_1 n^{-(q-r)} \;\le\; p^*_K \;\le\; c_2 n^{-(q-r)} \quad (\forall K \in \calK'),
  \qquad
  \log p^*_K \;=\; \sum_{e \in E(K)} \lambda^*_e,
  \qquad
  |\lambda^*_e| \;\le\; C_\lambda \log n.
\]
Let $\varepsilon := n^{-\alpha_\varepsilon}$ and $\delta := n^{-\alpha_\delta}$ with fixed exponents $\alpha_\varepsilon, \alpha_\delta > 0$, $\alpha_\delta < 1$, and $\kappa \in (0, 1)$, such that for some fixed $\alpha_\eta > 0$:
\begin{equation}
\begin{aligned}
  (M - 1 + \kappa)\alpha_\varepsilon + \tfrac{1}{2}\alpha_\delta + \alpha_\eta &< \tfrac{1}{2}, \\
  (M - 1 + \kappa)\alpha_\varepsilon + \alpha_\eta &< 1, \\
  (q - r) + \alpha_\delta - (M - 1)\alpha_\varepsilon &> \tfrac{1}{2}.
\end{aligned}
\label{eq:U1}
\end{equation}
Define the effective shrinkage $\tilde{\delta} := \delta \ee^{-M\delta}$, survival curve $\pi_i := (1 - \tilde{\delta})^i$, and stopping time
\[
  T \;:=\; \left\lceil \frac{\log(1/\varepsilon)}{-\log(1 - \tilde{\delta})} \right\rceil \;=\; \Theta(\delta^{-1}\log n),
  \qquad\text{so }\pi_T \in [\varepsilon(1 - \tilde{\delta}), \varepsilon]\text{ and }\pi_{T-1} > \varepsilon.
\]
Run the $T$-round discrete-bite nibble starting from $G_0 := G'$, $\calK_0 := \calK'$: at each round $i = 0, \dots, T - 1$, independently sample each $K \in \calK_i$ into the raw bite $B_i$ with probability $q_i(K) := \beta_i p^*_K$, where $\beta_i := \delta \pi_i^{-(M-1)}$ (so $q_i(K) \le c_2 n^{-1/2} < 1/2$ by~\eqref{eq:U1}); let $P_i := \{K \in B_i : E(K) \cap E(K') = \emptyset \text{ for all } K' \in B_i \setminus \{K\}\}$ be the isolated cliques, $C_i := B_i \setminus P_i$, and update $E(G_{i+1}) := E(G_i) \setminus \bigcup_{K \in P_i} E(K)$, $\calK_{i+1} := \{K \in \calK_i : E(K) \subseteq E(G_{i+1})\}$. Output the unordered packing $\calM := \bigsqcup_{i=0}^{T-1} P_i$ and leftover $L := G_T$.

Let $\calF_{\mathrm{lin}}$ be any family of at most $n^r$ nonempty edge-subsets $A \subseteq E(G')$ with $|A| \ge \mu_{\mathrm{lin}} \ge n^{\alpha_\varepsilon + \alpha_\delta + 2\alpha_\eta + \nu}$ (for some fixed $\nu > 0$), always including $E(G') \in \calF_{\mathrm{lin}}$. When $r = 2, q = 3$, let $\calF_{\mathrm{pair}}$ be any family of at most $n^2$ sets of pairwise-disjoint edge-pairs $Q = \{\{e_1(t), e_2(t)\} : 1 \le t \le d_Q\}$ such that $e_1(t), e_2(t) \in E(G')$ lie in no common triangle of $\calK'$, each edge appears in at most one pair of $Q$, and $d_Q \ge \mu_{\mathrm{pair}} \ge n^{2\alpha_\varepsilon + \alpha_\delta + 2\alpha_\eta + \nu}$.

Set $\bar{\eta} := n^{-\alpha_\eta}$ and define the good event $\calE_{\mathrm{good}} := \calE_T$, where $\calE_i$ asserts that for all $0 \le j \le i$:
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=2pt]
\item $\max_{e \in E(G_j)} |W_j(e)/\pi_j^{M-1} - 1| \le \bar{\eta}$, where $W_j(e) := \sum_{K \in \calK_j : e \in E(K)} p^*_K$;
\item $|A \cap E(G_j)| = (1 \pm \bar{\eta})\pi_j |A|$ for every $A \in \calF_{\mathrm{lin}}$;
\item $\#\{t : e_1(t), e_2(t) \in E(G_j)\} = (1 \pm \bar{\eta})\pi_j^2 d_Q$ for every $Q \in \calF_{\mathrm{pair}}$ (when $r = 2, q = 3$).
\end{enumerate}
Then for all sufficiently large $n$:
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=2pt]
\item $\Prob(\neg\calE_{\mathrm{good}}) \le n^{-5q}$.
\item Let $\calM_{\mathrm{good}}$ be the set of distinct unordered packings $\calM$ realized on $\calE_{\mathrm{good}}$. Then
\[
  \log|\calM_{\mathrm{good}}| \;\ge\; \Hme^{(r,q)}(G', \calK') - O\bigl((\varepsilon + \delta + \bar{\eta}\log n)\, m' \log n\bigr),
\]
where the implied constant depends only on $(r, q, c_0, c_1, c_2, C_\lambda, \alpha_\varepsilon, \alpha_\delta, \alpha_\eta, \kappa, \nu)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{Step 1 (Direct edge-Lipschitz conditional-variance Freedman bound).}
Fix a round $i \in \{0, \dots, T - 1\}$ and condition on any realization of $G_i$ satisfying $\eta_i := \max_{e \in E(G_i)} |W_i(e)/\pi_i^{M-1} - 1| \le \bar{\eta} \le 0.1$. Let $Z_B := \one\{B \in B_i\} \sim \Bern(q_i(B))$ be the independent raw indicators ($B \in \calK_i$), and write $C \sim B$ iff $C \neq B$ and $E(C) \cap E(B) \neq \emptyset$. Set the constant load threshold $k_0 := \lceil 8q/\alpha_\delta \rceil = O(1)$ and define
\[
  \calE_{\mathrm{load}} \;:=\; \left\{\max_{h \in E(G_i)} \sum_{C \in \calK_i : h \in E(C)} Z_C \;<\; k_0\right\}.
\]
For each $h \in E(G_i)$, $\sum_{C \ni h} Z_C$ is a sum of independent Bernoullis with mean $\beta_i W_i(h) \le 2\delta$. By Chernoff's bound, $\Prob(\sum_{C \ni h} Z_C \ge k_0 \mid G_i) \le (2\ee\delta/k_0)^{k_0} \le (2\ee)^{k_0} n^{-8q}$, so union-bounding over $|E(G_i)| \le n^r$ gives $\Prob(\neg\calE_{\mathrm{load}} \mid G_i) \le n^{-7q}$ for large $n$.

Now let $a = (a_h)_{h \in E(G_i)} \in \mathbb{R}_{\ge 0}^{E(G_i)}$ be any nonnegative edge-sensitivity vector with $a_{\max} := \max_h a_h$ and $A_2 := \sum_{h \in E(G_i)} a_h^2$. Let $f(Z)$ depend on $Z$ only through $E(G_{i+1}) = E(G_i) \setminus \bigcup_{B \in P_i} E(B)$ such that flipping the covered/uncovered status of edge $h$ changes $f$ by at most $a_h$. Order $\calK_i = (B_1, \dots, B_N)$ arbitrarily, set $\calF_t := \sigma(Z_{B_1}, \dots, Z_{B_t})$, and form the Doob martingale $Y_t := \Exp[f(Z) \mid \calF_t]$ with increment $D_t := Y_t - Y_{t-1} = (Z_{B_t} - q_i(B_t))\Delta_t$. Put $c_B := \sum_{h \in E(B)} a_h \le M a_{\max}$.

For any $t$ and fixed prefix $z_{<t}$, let $Z^{(1)}, Z^{(0)}$ agree with $z_{<t}$ before $t$, equal $1$ and $0$ at $B = B_t$, and share the independent suffix $Z_{>t}$. Changing $Z_B$ from $0$ to $1$ either adds $B$ to $P_i$ (if no $C \sim B$ has $Z_C = 1$, changing $f$ by at most $c_B \le M a_{\max}$) or removes at most $M$ mutually edge-disjoint isolated blocks $C \sim B$ from $P_i$ (one per edge of $B$, changing $f$ by at most $M^2 a_{\max}$). Thus $|D_t| \le M^2 a_{\max}$ deterministically everywhere. Moreover, for every suffix $Z_{>t}$, only $B$ and conflicting neighbors $C \sim B$ with $Z_C = 1$ can change isolation, so $|f(Z^{(1)}) - f(Z^{(0)})| \le c_B + \sum_{C \sim B, C < B} c_C Z_C + \sum_{C \sim B, C > B} c_C Z_C$. Taking $\Exp[\,\cdot \mid \calF_{t-1}]$ over the independent suffix $Z_{>t}$ yields
\[
  |\Delta_t| \;\le\; c_B + \sum_{C \sim B,\, C < B} c_C Z_C + \sum_{C \sim B,\, C > B} c_C q_i(C).
\]
Squaring via $(u+v+w)^2 \le 3(u^2+v^2+w^2)$ and summing $q_i(B)\Delta_B^2$ over $B \in \calK_i$ on the event $\calE_{\mathrm{load}}$ (using $\sum_{C \sim B} q_i(C) \le 2M\delta$, $\sum_{C \sim B, C < B} Z_C \le M k_0$, and $c_B^2 \le M\sum_{h \in E(B)} a_h^2$):
\begin{align*}
  \sum_B q_i(B) c_B^2 &\;\le\; M \sum_h a_h^2 \sum_{B \ni h} q_i(B) \;\le\; 2M\delta A_2, \\
  \sum_B q_i(B)\Biggl(\sum_{C \sim B,\, C < B} c_C Z_C\Biggr)^2 &\;\le\; M k_0 \sum_C c_C^2 Z_C \sum_{B \sim C} q_i(B) \;\le\; 2M^3 k_0^2 \delta A_2, \\
  \sum_B q_i(B)\Biggl(\sum_{C \sim B,\, C > B} c_C q_i(C)\Biggr)^2 &\;\le\; 2M\delta \sum_C c_C^2 q_i(C) \sum_{B \sim C} q_i(B) \;\le\; 8M^3 \delta^3 A_2.
\end{align*}
Hence on $\calE_{\mathrm{load}}$, the total predictable quadratic variation satisfies $V := \sum_{t=1}^N \Var(D_t \mid \calF_{t-1}) \le V_* := (6M + 6M^3 k_0^2 + 24M^3 \delta^2)\delta A_2 = O(\delta A_2)$. By the Bennett-type joint deviation-and-variance inequality of Freedman~\cite[Theorem~1.6]{Freedman1975} together with the elementary lower bound $(1+u)\log(1+u) - u \ge \frac{u^2}{2(1+u/3)}$ ($u \ge 0$), for every $\lambda > 0$,
\begin{equation}
\begin{aligned}
  \Prob\bigl(|f(Z) - \Exp[f(Z) \mid G_i]| \ge \lambda \;\big|\; G_i\bigr)
  &\;\le\; \Prob(|Y_N - Y_0| \ge \lambda \text{ and } V \le V_*) + \Prob(\neg\calE_{\mathrm{load}} \mid G_i) \\
  &\;\le\; 2\exp\!\left(-\frac{\lambda^2}{2(V_* + M^2 a_{\max}\lambda/3)}\right) + n^{-7q}.
\end{aligned}
\label{eq:U2}
\end{equation}

\textbf{Step 2 (Exact drift without root conditioning and inclusion--exclusion).}
Still conditioned on $G_i$ with $\eta_i \le \bar{\eta}$, write $\beta_i W_i(h) = \delta(1 + y_h)$ ($|y_h| \le \eta_i$). For each $K' \in \calK_i$, any $K'' \in N(K') := \{K'' \in \calK_i \setminus \{K'\} : K'' \sim K'\}$ sharing at least two edges with $K'$ satisfies $|K' \cap K''| \ge r + 1$, so by Lemma~\ref{lem:1.3}(2) the multiplicity excess $\sum_{h \in E(K')} \beta_i W_i(h) - \sum_{K'' \in N(K')} q_i(K'')$ is at most $M q_i(K') + M\sum_{s=r+1}^{q-1}\binom{q}{s} n^{q-s}\max q_i = O(\beta_i n^{-1})$. Likewise $\sum_{K'' \in N(K')} q_i(K'')^2 \le 2M\delta \max q_i = O(\beta_i n^{-1})$. Using $1 - x = \exp(-x - O(x^2))$ and $\tilde{\delta} = \delta \ee^{-M\delta}$ gives
\[
  \Prob(K' \in P_i \mid G_i) \;=\; q_i(K')\,\ee^{-M\delta}\Biggl(1 - \delta\sum_{h \in E(K')} y_h + O\bigl(\delta^2\eta_i^2 + \beta_i n^{-1}\bigr)\Biggr).
\]
Because $P_i$ is pairwise edge-disjoint, the events $A_f := \{f \text{ covered by } P_i\}$ satisfy $\Prob(A_f \mid G_i) = \sum_{K' \ni f} \Prob(K' \in P_i \mid G_i) = \tilde{\delta}(1 + y_f) + O(\delta^2\eta_i + \delta\beta_i n^{-1})$, and therefore
\begin{equation}
  1 - \Prob(A_f \mid G_i) \;=\; (1 - \tilde{\delta})\Biggl(1 - \frac{\tilde{\delta}}{1 - \tilde{\delta}} y_f + O\bigl(\delta^2\eta_i + \delta\beta_i n^{-1}\bigr)\Biggr).
\label{eq:U3}
\end{equation}

Next, let $S = \{f_1, \dots, f_k\} \subseteq E(G_i)$ be any set of $k \in \{2, \dots, M - 1\}$ distinct edges (either $S \subseteq F_K := E(K) \setminus \{e\}$ for $K \in \calK_i$, or $S = \{e_1(t), e_2(t)\} \in Q$ for $Q \in \calF_{\mathrm{pair}}$). Then $\bigcap_{j=1}^k A_{f_j}$ is the disjoint union of $\{K'_1, \dots, K'_k \in P_i\}$ over $(K'_1, \dots, K'_k) \in \prod_{j=1}^k \calK_i(f_j)$:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
\item Tuples with a repeated block $K'_a = K'_b$ ($a < b$) require $K'_a \supseteq f_a \cup f_b$ ($|f_a \cup f_b| \ge r + 1$, at most $n^{q-r-1}$ choices, weight $O(\beta_i n^{-1})$), contributing at most $O(\beta_i n^{-1})$ total probability (and $0$ when $S \in Q \in \calF_{\mathrm{pair}}$, since $e_1(t), e_2(t)$ lie in no common triangle).
\item Distinct tuples with a conflict $K'_a \sim K'_b$ have $\Prob(K'_1, \dots, K'_k \in P_i) = 0$. In the product $\prod_{j=1}^k \Prob(A_{f_j})$, let $g \in E(K'_a) \cap E(K'_b)$ be a shared edge. If $g \neq f_b$, fixing $K'_a \ni f_a$ (sum at most $2\delta$) and picking $g \in E(K'_a)$ ($M$ choices) leaves at most $n^{q-r-1}$ choices for $K'_b \supseteq f_b \cup g$ (weight $O(\beta_i n^{-1})$); if $g = f_b$, then $K'_a \supseteq f_a \cup f_b$ has weight $O(\beta_i n^{-1})$ while $K'_b \ni f_b$ has total weight $O(\delta)$. In both cases the contribution is $O(\delta\beta_i n^{-1})$.
\item Pairwise edge-disjoint tuples $(K'_1, \dots, K'_k)$ have common-neighbor set $N(K'_a) \cap N(K'_b)$ ($a < b$) consisting of cliques containing $g_1 \cup g_2$ for distinct $g_1 \in E(K'_a), g_2 \in E(K'_b)$ ($|g_1 \cup g_2| \ge r + 1$), total weight at most $M^2 c_2 \beta_i n^{-1}$, so $\Prob(K'_1, \dots, K'_k \in P_i) = (1 + O(\beta_i n^{-1}))\prod_{j=1}^k \Prob(K'_j \in P_i)$.
\end{itemize}
By inclusion--exclusion over $S \subseteq F_K$ (and $S = \{e_1(t), e_2(t)\}$),
\begin{equation}
\begin{aligned}
  \Prob\bigl(F_K \subseteq E(G_{i+1}) \mid G_i\bigr)
  &\;=\; \prod_{f \in F_K}\bigl(1 - \Prob(A_f \mid G_i)\bigr) + O(\beta_i n^{-1}) \\
  &\;=\; (1 - \tilde{\delta})^{M-1}\Biggl(1 - \frac{\tilde{\delta}}{1 - \tilde{\delta}}\sum_{f \in F_K} y_f + O\bigl(\delta^2\eta_i + \beta_i n^{-1}\bigr)\Biggr),
\end{aligned}
\label{eq:U4}
\end{equation}
and for any intact pair $\{e_1, e_2\} \in Q \in \calF_{\mathrm{pair}}$ ($r = 2, q = 3$), $\Prob(e_1, e_2 \in E(G_{i+1}) \mid G_i) = (1 - \tilde{\delta})^2 (1 + O(\delta\eta_i + \beta_i n^{-1}))$.

Fix $e \in E(G_i)$ and define the unconditional, root-free auxiliary statistic
\[
  \widetilde{W}_{i+1}(e) \;:=\; \sum_{K \in \calK_i : e \in E(K)} p^*_K\, \one\bigl\{F_K \subseteq E(G_{i+1})\bigr\},
\]
which equals $W_{i+1}(e)$ identically whenever $e \in E(G_{i+1})$. Multiplying~\eqref{eq:U4} by $p^*_K/\pi_i^{M-1}$, summing over $K \ni e$ (with $\sum_{K \ni e} p^*_K/\pi_i^{M-1} = 1 + y_e$), and dividing by $(1 - \tilde{\delta})^{M-1}$ yields
\begin{equation}
  \left|\frac{\Exp[\widetilde{W}_{i+1}(e) \mid G_i]}{\pi_{i+1}^{M-1}} - 1\right| \;\le\; \eta_i + (M - 1)\frac{\tilde{\delta}}{1 - \tilde{\delta}}(1 + \eta_i)\eta_i + O(\delta^2\eta_i + \beta_i n^{-1}) \;\le\; \bigl(1 + (M - 1 + \kappa)\tilde{\delta}\bigr)\eta_i + C_1 \beta_i n^{-1},
\label{eq:U5}
\end{equation}
since $\frac{(M-1)(1+\eta_i)}{1 - \tilde{\delta}} + O(\delta) \le M - 1 + \kappa$ for large $n$.

\textbf{Step 3 (Concentration and Gronwall unrolling).}
Apply~\eqref{eq:U2} to all three tracked families:
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=2pt]
\item For $f = \widetilde{W}_{i+1}(e)$, set $a_e := 0$ and $a_h := w_e(h) = \sum_{K \in \calK_i : e, h \in E(K)} p^*_K \le c_2 n^{-(r - |e \cap h|)}$ for $h \neq e$. Then $a_{\max} \le c_2/n$ and $A_2 = \sum_{h \neq e} w_e(h)^2 \le c_2^2 \sum_{j=0}^{r-1} \binom{r}{j} n^{r-j} n^{-2(r-j)} = O(1/n)$, so $V_* = O(\delta/n)$. Taking $\lambda := C_2\sqrt{(\delta\log n)/n}$ (with $\alpha_\delta < 1$, so $a_{\max}\lambda = o(\delta/n)$) gives failure probability at most $2 n^{-7q}$ per edge $e$. Uniformly over $e \in E(G_{i+1})$ with conditional probability at least $1 - 2 n^{r-7q}$,
\[
  \eta_{i+1} \;\le\; \bigl(1 + (M - 1 + \kappa)\tilde{\delta}\bigr)\eta_i + C_3\Biggl(\delta\pi_i^{-(M-1)} n^{-1} + \pi_i^{-(M-1)}\sqrt{\frac{\delta\log n}{n}}\Biggr).
\]
Unrolling from $\eta_0 = 0$ via $\prod_{j=i+1}^{T-1}(1 + (M - 1 + \kappa)\tilde{\delta}) \le (\pi_i/\pi_T)^{M - 1 + \kappa}$ and $\sum_{i=0}^{T-1}\pi_i^\kappa = O(\delta^{-1})$ gives
\[
  \max_{0 \le i \le T} \eta_i \;\le\; O\Biggl(\varepsilon^{-(M-1+\kappa)} n^{-1} + \varepsilon^{-(M-1+\kappa)}\sqrt{\frac{\log n}{\delta n}}\Biggr) \;=\; o\Biggl(\frac{\bar{\eta}}{\log n}\Biggr)
\]
by the first two inequalities of~\eqref{eq:U1}.

\item For $f = |A \cap E(G_{i+1})|$ ($A \in \calF_{\mathrm{lin}}$), set $a_h := \one\{h \in A \cap E(G_i)\}$, so $a_{\max} \le 1$ and $A_2 = |A \cap E(G_i)| \le 2\pi_i |A|$ on $\calE_i$. By~\eqref{eq:U3} and~\eqref{eq:U2} with $\lambda = C_2\sqrt{\delta\pi_i |A|\log n}$ (noting $a_{\max}\lambda \ll V_*$ since $\delta\pi_i |A| \ge \delta\varepsilon\mu_{\mathrm{lin}} \gg \log n$), the relative error $\theta_i(A) := \bigl|\frac{|A \cap E(G_i)|}{\pi_i |A|} - 1\bigr|$ obeys $\theta_{i+1}(A) \le \theta_i(A) + 2\tilde{\delta}\eta_i + O\bigl(\delta\beta_i n^{-1} + \sqrt{(\delta\log n)/(\pi_i |A|)}\bigr)$. Summing over $i < T$ gives $\theta_T(A) \le O(\log n)\max_i \eta_i + O\bigl(n^{-1}\varepsilon^{-(M-1)}\bigr) + O\bigl(\sqrt{(\log n)/(\delta\varepsilon\mu_{\mathrm{lin}})}\bigr) = o(\bar{\eta})$.

\item For $f = \#\{t : e_1(t), e_2(t) \in E(G_{i+1})\}$ ($Q \in \calF_{\mathrm{pair}}$, $r=2, q=3$), set $a_h := 1$ on edges of intact pairs $Q_i$, so $a_{\max} \le 1$ and $A_2 = 2|Q_i| \le 4\pi_i^2 d_Q$ on $\calE_i$. Applying~\eqref{eq:U2} with $\lambda = C_2\sqrt{\delta\pi_i^2 d_Q \log n}$ and summing over $i < T$ gives relative error $O(\log n)\max_i \eta_i + O\bigl(n^{-1}\varepsilon^{-(M-1)}\bigr) + O\bigl(\sqrt{(\log n)/(\delta\varepsilon^2\mu_{\mathrm{pair}})}\bigr) = o(\bar{\eta})$.
\end{enumerate}
Union-bounding conditional failure probabilities over all $T \le n$ rounds and all $O(n^r)$ tracked statistics yields $\Prob(\neg\calE_{\mathrm{good}}) \le n^{-5q}$, proving (i).

\textbf{Step 4 (Cross-entropy lower bound).}
Because $(B_0, \dots, B_{T-1})$ is bijectively determined by $(\calM, (P_0, \dots, P_{T-1}), (C_0, \dots, C_{T-1}))$ and $G_i$ is determined by $(P_0, \dots, P_{i-1})$, the chain rule gives
\[
  H(\calM) \;=\; \underbrace{\sum_{i=0}^{T-1} H(B_i \mid G_i)}_{\text{(I)}} \;-\; \underbrace{H(C_0, \dots, C_{T-1} \mid P_0, \dots, P_{T-1})}_{\text{(II)}} \;-\; \underbrace{H(P_0, \dots, P_{T-1} \mid \calM)}_{\text{(III)}}.
\]
Iterating~\eqref{eq:U3} on $\calE_i$ (with $\Prob(\neg\calE_{\mathrm{good}}) \le n^{-5q}$) gives
\begin{equation}
  \Prob\bigl(e \in E(G_i)\bigr) \;=\; \pi_i\bigl(1 \pm O(\bar{\eta}\log n)\bigr) \pm O(n^{-5q}) \qquad (0 \le i \le T).
\label{eq:U6}
\end{equation}
We bound the three terms in turn:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
\item \emph{Term (I):} Given $G_i$, $B_i$ is a product of independent $\Bern(q_i(K))$ bits ($q_i(K) \le c_2 n^{-1/2} < 1/2$). Using $h_2(q) = q(-\log q + 1) - O(q^2)$,
\[
  H(B_i \mid G_i) \;=\; \Exp\!\left[\sum_{K \in \calK_i} q_i(K)\bigl(-\log p^*_K - \log\delta + (M - 1)\log\pi_i + 1\bigr)\right] - O\!\left(\Exp\!\left[\sum_{K \in \calK_i} q_i(K)^2\right]\right).
\]
Since $\sum_{K \in \calK_i} q_i(K) = \frac{\beta_i}{M}\sum_{e \in E(G_i)} W_i(e)$ equals $b'\delta\pi_i(1 \pm 3\bar{\eta})$ on $\calE_i$ and $\Prob(\neg\calE_i)|\calK'|\log n \le n^{q - 5q}\log n = o(T^{-1})$, we have $\Exp[\sum_{K \in \calK_i} q_i(K)] = b'\delta\pi_i(1 \pm 3\bar{\eta}) + o(T^{-1})$. By strictness in~\eqref{eq:U1}, $\max q_i = o(n^{-1/2})$, so the quadratic remainder sums in expectation to at most $(\max q_i)\sum_i \Exp[\sum_{K \in \calK_i} q_i(K)] = o(n^{-1/2} b') = o(n^{r - 1/2})$. Substituting $-\log p^*_K = -\sum_{e \in E(K)} \lambda^*_e$ ($|\lambda^*_e| \le C_\lambda \log n$), on $\calE_i$ we have $\sum_{K \in \calK_i} q_i(K)(-\log p^*_K) = -\delta\sum_{e \in E(G_i)} \lambda^*_e \pm O(\delta\bar{\eta}\pi_i m'\log n)$. Taking expectations via~\eqref{eq:U6}, summing over $i = 0, \dots, T - 1$ using $\sum_{i=0}^{T-1} \delta\pi_i = \frac{\delta}{\tilde{\delta}}(1 - \pi_T) = 1 + O(\delta + \varepsilon)$, $-\sum_{e \in E(G')} \lambda^*_e = S^*(G', \calK')$, and $\sum_{i=0}^{T-1} \tilde{\delta}\pi_i \log\pi_i = -1 + O((\delta + \varepsilon)\log n)$, yields
\[
  \text{(I)} \;=\; S^*(G', \calK') + b'\bigl(-\log\delta + 1 - (M - 1)\bigr) \pm O\bigl((\varepsilon + \delta + \bar{\eta}\log n)\, m'\log n\bigr).
\]

\item \emph{Term (II):} Since $(P_0, \dots, P_{i-1})$ determines $G_i$, subadditivity gives $\text{(II)} \le \sum_{i=0}^{T-1} H(C_i \mid G_i)$. On $\calE_i$, $\Prob(K \in C_i \mid G_i) \le 2M\delta q_i(K) \le 1/2$; using $h_2(x) \le x\log(\ee/x)$ (increasing on $[0, 1/2]$) and bounding $\neg\calE_i$ by $|\calK'|\log 2$ gives $\text{(II)} \le O(\delta b'\log n) + o(1)$.

\item \emph{Term (III):} Given $\calM = M_0$, specifying $(P_0, \dots, P_{T-1})$ assigns each block $K \in M_0$ its round label $I(K) \in \{0, \dots, T - 1\}$. Define the deterministic law $r_i := \frac{\tilde{\delta}\pi_i}{1 - \pi_T}$ ($0 \le i \le T - 1$) and the product reference law $Q_{M_0}(\ell) := \prod_{K \in M_0} r_{\ell(K)}$. By Gibbs's inequality (valid even for $M_0 = \emptyset$, where both sides are $0$),
\[
  H(P_0, \dots, P_{T-1} \mid \calM = M_0) \;\le\; \Exp\!\left[\sum_{i=0}^{T-1} |P_i|\,(-\log r_i) \,\middle|\, \calM = M_0\right].
\]
Taking expectation over $\calM$ and using $-\log r_i = -\log\tilde{\delta} - \log\pi_i + \log(1 - \pi_T) \in (0, -\log\delta + M\delta - \log\pi_i]$ together with $\Exp[|P_i|] \le \Exp[|B_i|] \le b'\delta\pi_i(1 + 3\bar{\eta}) + o(T^{-1})$ gives
\[
  \text{(III)} \;\le\; \sum_{i=0}^{T-1} \Exp[|P_i|]\,(-\log r_i) \;\le\; b'(-\log\delta + 1) + O\bigl((\varepsilon + \delta + \bar{\eta}\log n)\, b'\log n\bigr).
\]
\end{itemize}
Subtracting (II) and (III) from (I) cancels $b'(-\log\delta + 1)$ identically, leaving $H(\calM) \ge \Hme^{(r,q)}(G', \calK') - O((\varepsilon + \delta + \bar{\eta}\log n)\, m'\log n)$. Conditioning on $I_{\mathrm{good}} := \one\{\calE_{\mathrm{good}}\}$ loses at most $\log 2 + n^{-5q} \cdot n^q \log 2 = O(1)$, proving (ii).
\end{proof}

\section{Dense Irregular-Host Maximum-Entropy Enumeration}
\label{sec:dense}

\subsection{Statement of Theorem~\ref{thm:2}}

\begin{maintheorem}[Dense-host maximum-entropy enumeration for all fixed $q > r \ge 2$]
\label{thm:2}
Fix integers $q > r \ge 2$, set $M := \binom{q}{r} \ge 3$, and define
\[
  s^*(r, q) \;:=\; \frac{1}{2(M - 1)^2 + 3} \;>\; 0.
\]
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=3pt]
\item \textbf{Uniformly bounded optimizer (unconditional).} There exist explicit constants $c_{r,q}^{\mathrm{opt}} > 0$ and $0 < c_1(r,q) \le c_2(r,q) < \infty$ such that for all sufficiently large $n$ and every $r$-graph $G$ on $n$ vertices with $\delta_{r-1}(G) \ge (1 - c_{r,q}^{\mathrm{opt}})n$, $G$ admits a unique maximum-entropy fractional $K_q^{(r)}$-decomposition $p^* \in \calP(G)$, which is strictly positive and satisfies
\[
  c_1(r, q)\, n^{-(q-r)} \;\le\; p^*_K \;\le\; c_2(r, q)\, n^{-(q-r)} \qquad \forall\, K \in \calK_q^{(r)}(G).
\]
Moreover, $\log|\calD_{K_q^{(r)}}(G)| \le \Hme^{(r,q)}(G) + O_{r,q}(n^{r - \frac{1}{M-1}})$ holds without divisibility (with $\log 0 := -\infty$).

\item \textbf{Power-saving enumeration for all $q > r \ge 2$ (conditional on~\cite[Theorem~1.7]{DelcourtPostle2024}).} Assuming the Refined Omni-Absorber Theorem of Delcourt and Postle~\cite[Theorem~1.7]{DelcourtPostle2024} (with minimum-codegree threshold $\varepsilon_{\mathrm{DP}}(r, q) > 0$), set $c_{r,q} := \min\bigl(\frac{1}{2} c_{r,q}^{\mathrm{opt}},\, \varepsilon_{\mathrm{DP}}(r, q),\, \frac{1}{4(M-1)},\, \frac{1}{4}\bigr) > 0$. Then for every $s \in (0, s^*(r, q))$, every sufficiently large $n \ge n_0(r, q, s)$, and every $K_q^{(r)}$-divisible $r$-graph $G$ on $n$ vertices with $\delta_{r-1}(G) \ge (1 - c_{r,q})n$,
\[
  \log\bigl|\calD_{K_q^{(r)}}(G)\bigr| \;=\; \Hme^{(r,q)}(G) + O_{r,q,s}\bigl(n^{r - s}\bigr).
\]

\item \textbf{Unconditional peer-reviewed case $(r, q) = (2, 3)$ via~\cite[Theorem~1.2]{BKLO2016}.} Set $c'_{2,3} := \min\bigl(\frac{1}{2} c_{2,3}^{\mathrm{opt}},\, 10^{-3}\bigr) > 0$. Relying solely on Barber--K\"uhn--Lo--Osthus~\cite[Theorem~1.2]{BKLO2016}, every sufficiently large $K_3$-divisible graph $G$ on $n$ vertices with $\delta(G) \ge (1 - c'_{2,3})n$ satisfies
\[
  \log\TD(G) \;=\; \Hme(G) + O\bigl(n^{2 - 1/100}\bigr).
\]
\end{enumerate}
\end{maintheorem}

For $(r, q) = (2, 3), (3, 4), (2, 4)$, Part~(2) yields $s^* = 1/11, 1/21, 1/53$. The upper bound in Part~(1) follows immediately from Theorem~\ref{thm:1} and Corollary~\ref{cor:1.5}.

\subsection{Johnson-scheme spectral inversion and Banach contraction}

Let $E_0 := \binom{[n]}{r}$, let $W_{i,j} \in \{0,1\}^{\binom{[n]}{i} \times \binom{[n]}{j}}$ be the inclusion matrix, and set $L_0 := \binom{n-r}{q-r}^{-1} W_{r,q} W_{r,q}^\top$, $U_i := \im(W_{i,r}^\top)$, $V_0 := U_0$, $V_i := U_i \cap U_{i-1}^\perp$, and $M_s := \binom{n-s}{r-s}^{-1} W_{s,r}^\top W_{s,r}$ ($0 \le s \le r$).

\begin{lemma}[Exact $J(n, r)$ spectrum and uniform $\ell_\infty$ inverse]
\label{lem:2.1A}
For $q > r \ge 2$ and $n \ge q + r$:
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=2pt]
\item $\mathbb{R}^{E_0} = \bigoplus_{i=0}^r V_i$ orthogonally, $V_i = W_{i,r}^\top(\ker W_{i-1, i})$, and $\dim V_i = \binom{n}{i} - \binom{n}{i-1}$.
\item $L_0|_{V_i} = \mu_i^{(r,q)}(n) I_{V_i}$ with $\mu_i^{(r,q)}(n) = \binom{q-i}{r-i}\binom{n-r-i}{q-r}/\binom{n-r}{q-r} > 0$.
\item $M_s|_{V_i} = c_{s,i}(n) I_{V_i}$ with $c_{s,i}(n) = \one_{s \ge i}\binom{r-i}{s-i}\binom{n-s-i}{r-s}/\binom{n-s}{r-s}$, and $\|M_s\|_{\infty\to\infty} = \binom{r}{s}$.
\item $L_0^{-1} = \sum_{s=0}^r \gamma_s(n) M_s$, where $\gamma_s(n) = \gamma_s^\infty + O_{r,q}(n^{-1})$ and $\gamma_s^\infty = \sum_{j=s}^r (-1)^{j-s}\binom{r-s}{j-s}\binom{q-j}{r-j}^{-1}$ ($\gamma_r^\infty = 1$).
\item $\lim_{n\to\infty} \|L_0^{-1}\|_{\infty\to\infty} = K_{r,q} := \sum_{s=0}^r |\gamma_s^\infty|\binom{r}{s} < \infty$, and for $|e \cap f| = j \in \{0, \dots, r\}$, $|(L_0^{-1})_{e,f}| \le (|\gamma_j^\infty| + O_{r,q}(n^{-1}))/\binom{n-j}{r-j} = O_{r,q}(n^{-(r-j)})$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $0 \le i \le k \le m$ with $n \ge m + i$ and $u \in \ker(W_{i-1, i})$, setting $\sigma_t(E) := \sum_{|T \cap E| = t} u_T$ gives $(i - t)\sigma_t(E) + (t + 1)\sigma_{t+1}(E) = 0$, whence $\sigma_t(E) = (-1)^{i-t}\binom{i}{t}(W_{i,k}^\top u)_E$. Expanding $(W_{k,m} W_{i,m}^\top u)_E$ via Pascal's finite-difference identity $\sum_{d=0}^i (-1)^d \binom{i}{d}\binom{X-d}{Y} = \binom{X-i}{Y-i}$ (with $X = n - k \ge i$, $Y = n - m \ge i$) yields
\begin{equation}
  W_{k,m} W_{i,m}^\top u \;=\; \binom{n - k - i}{m - k} W_{i,k}^\top u.
\label{eq:3.1}
\end{equation}
Combined with $W_{a,b} W_{b,c} = \binom{c-a}{b-a} W_{a,c}$, this establishes $V_i = W_{i,r}^\top(\ker W_{i-1,i})$ orthogonally and verifies (2)--(3) directly. For full row rank of $W_{j, j+1}$ ($0 \le j \le r - 1$), checking entrywise (diagonal entries $n - j = (n - 2j) + j$, adjacent pairs sharing $j - 1$ elements equal $1$, other pairs $0$) gives
\[
  W_{j, j+1} W_{j, j+1}^\top \;=\; (n - 2j) I + W_{j-1, j}^\top W_{j-1, j}
\]
(with zero second term when $j = 0$). Since $n - 2j \ge q + r - 2(r - 1) > 0$, $W_{j, j+1} W_{j, j+1}^\top \succ 0$, so $W_{j, j+1}^\top$ is injective and $\dim V_i = \dim\ker(W_{i-1, i}) = \binom{n}{i} - \binom{n}{i-1}$. Parts~(4)--(5) follow by inverting the upper-triangular system $\sum_{s=i}^r c_{s,i}(n)\gamma_s(n) = (\mu_i^{(r,q)}(n))^{-1}$ and observing that for $|e \cap f| = j$, all terms $s < j$ contribute $O(n^{-(r-s)}) = O(n^{-(r-j)-1})$.
\end{proof}

\begin{lemma}[Uniformly bounded dual potentials and sparse-deletion perturbation]
\label{lem:2.1B}
Fix $q > r \ge 2$. There exist explicit constants $c_{r,q}^{\mathrm{opt}} > 0$ and $R_0 \in (0, \frac{1}{4M})$ such that for all sufficiently large $n \ge n_1(r, q)$:
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=2pt]
\item If $\delta_{r-1}(G) \ge (1 - \eta)n$ with $\eta \le c_{r,q}^{\mathrm{opt}}$, set $B_G := P_G L_0^{-1} I_G \succ 0$ and define $F_G(x)$ by
\[
  \bigl(F_G(x)\bigr)_e \;:=\; \sum_{K \in \calK_q^{(r)}(G) : e \subseteq K} \binom{n-r}{q-r}^{-1}\exp\!\Biggl(\sum_{f \in E(K)} x_f\Biggr) - 1.
\]
Then $T_G(x) := x - B_G F_G(x)$ is a $\frac{1}{2}$-contraction mapping $\calB_{R_0} := \{\|x\|_\infty \le R_0\}$ into itself. Its unique fixed point $x^*$ satisfies $\|x^*\|_\infty \le C_{r,q}^{\mathrm{pot}}\eta$, and $p^*_K := \binom{n-r}{q-r}^{-1}\exp(\sum_{e \in E(K)} x^*_e)$ is the unique maximum-entropy fractional $K_q^{(r)}$-decomposition of $G$, satisfying $c_1(r,q) n^{-(q-r)} \le p^*_K \le c_2(r,q) n^{-(q-r)}$ (with $c_1 = \ee^{-M R_0}(q-r)!$, $c_2 = 2\ee^{M R_0}(q-r)!$) and $S^*(G) = \frac{|E(G)|}{M}\log\binom{n-r}{q-r} - \sum_{e \in E(G)} x^*_e$.
\item If moreover $\delta_{r-1}(G) \ge (1 - \frac{1}{2} c_{r,q}^{\mathrm{opt}})n$ and $H \subseteq G$ satisfies $\Delta_{r-1}(H) \le \eta_H n$ ($\eta_H \le \frac{1}{2} c_{r,q}^{\mathrm{opt}}$), then $G' := G \setminus H$ satisfies $\|x'^* - x^*|_{E(G')}\|_\infty \le C_{r,q}^{\mathrm{pert}}\eta_H$ and
\[
  \bigl|\Hme^{(r,q)}(G') - \Hme^{(r,q)}(G)\bigr| \;\le\; C_{r,q}^{\mathrm{ent}}\bigl(|E(H)|\log n + \eta_H n^r\bigr) \;\le\; C'_{r,q}\eta_H n^r \log n.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
For any $H_0$ with $\Delta_{r-1}(H_0) \le \eta_0 n$ and any $e \in E_0$, counting edges $f \in E(H_0)$ with $|e \cap f| = j \in \{0, \dots, r-1\}$ via their $r - j$ $(r-1)$-subsets $T \subset f$ satisfying $T \cap e = e \cap f$ yields $|\{f \in E(H_0) : |e \cap f| = j\}| \le \frac{\binom{r}{j}}{(r-j)!}\eta_0 n^{r-j}(1 + O_r(n^{-1}))$. Extending $e \cup f$ to $q$-sets and dividing by $\binom{n-r}{q-r}$ retains the exact factor $\eta_0$ outside the $O(n^{-1})$ relative error:
\begin{equation}
  \frac{|\{K \in \binom{V}{q} : e \subseteq K,\, E(K) \cap (E(H_0) \setminus \{e\}) \neq \emptyset\}|}{\binom{n-r}{q-r}} \;\le\; \bigl(C_1(r, q) + O_{r,q}(n^{-1})\bigr)\eta_0,
\label{eq:3.2}
\end{equation}
where $C_1(r, q) = \sum_{j=\max(0, 2r-q)}^{r-1} \frac{\binom{r}{j}(q-r)!}{(r-j)!(q-2r+j)!} = M - 1$ by Vandermonde's identity. Applying~\eqref{eq:3.2} to $H_0 = \bar{G}$ ($\eta_0 = \eta$) gives $\|F_G(0)\|_\infty \le (C_1 + O(n^{-1}))\eta$, $\|P_G L_0 I_G - DF_G(0)\|_{\infty\to\infty} \le M(C_1 + O(n^{-1}))\eta$, and $\|P_G L_0^{-1} I_{\bar{G}}\|_{\infty\to\infty} \le (K_{r,q} - 1 + O(n^{-1}))\eta$, whence $\|I - B_G DF_G(0)\|_{\infty\to\infty} \le (C_2 + O(n^{-1}))\eta$ with $C_2 := M(K_{r,q} C_1 + K_{r,q} - 1)$. For $x \in \calB_{R_0}$ ($R_0 \le \frac{1}{4M}$), $\|DF_G(x) - DF_G(0)\|_{\infty\to\infty} \le M^2 R_0 \ee^{1/4}$. Setting $R_0 := \min\bigl(\frac{1}{4M},\, \frac{1}{4(K_{r,q}+0.1)M^2 \ee^{1/4}}\bigr)$ and $c_{r,q}^{\mathrm{opt}} := \min\bigl(\frac{1}{5C_2},\, \frac{R_0}{4(K_{r,q}+0.1)C_1}\bigr)$, for large $n$ the slack in $K_{r,q} + 0.1$ absorbs all $O(n^{-1})$ relative errors, giving $\|DT_G(x)\|_{\infty\to\infty} \le \frac{1}{5} + \frac{1}{4} + \frac{1}{20} = \frac{1}{2}$ and $\|T_G(0)\|_\infty \le \frac{1}{4} R_0$. Banach's fixed-point theorem yields Part~(1).

For Part~(2), applying~\eqref{eq:3.2} to $H_0 = H$ at the trial point $x^{(0)} := x^*|_{E(G')} \in \calB_{R_0}$ gives $\|F_{G'}(x^{(0)})\|_\infty \le 2\ee^{M R_0} C_1 \eta_H$ (for all $\eta_H \ge 0$, with $\eta_H$ factored outside $O(n^{-1})$), hence $\|x'^* - x^{(0)}\|_\infty \le 2\|B_{G'} F_{G'}(x^{(0)})\|_\infty \le C_{r,q}^{\mathrm{pert}}\eta_H$. Subtracting the dual entropy identities gives $|\Hme^{(r,q)}(G') - \Hme^{(r,q)}(G)| \le O_{r,q}(|E(H)|\log n + \eta_H n^r)$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:2}(2) (general \texorpdfstring{$q > r \ge 2$}{q > r >= 2})}

Fix $s \in (0, s^*(r, q))$ where $s^*(r, q) = \frac{1}{2p^2 + 3}$ ($p := M - 1 \ge 2$), and define the positive gap $\tau := \frac{1}{2} - (p^2 + \frac{3}{2})s > 0$ together with the explicit exponents
\begin{equation}
  \alpha_X = \alpha_\eta = \alpha_\delta \;:=\; s + \frac{\tau}{4(p^2 + 2)},
  \qquad
  \alpha_\varepsilon \;:=\; p\alpha_X + \frac{\tau}{4p},
  \qquad
  \kappa \;:=\; \min\!\left(\frac{\tau}{8\alpha_\varepsilon},\; \frac{1}{2}\right).
\label{eq:3.3}
\end{equation}
Then $\kappa \in (0, 1/2] \subset (0, 1)$ for every $s \in (0, s^*(r, q))$ and every $q > r \ge 2$, and direct algebra confirms all constraints simultaneously: (i) $\alpha_X = \alpha_\eta = \alpha_\delta > s$ and $\alpha_\varepsilon > p\alpha_X$; (ii) $\alpha_X < \frac{1}{2p^2 + 3} < \frac{q-r}{p} \le \frac{1}{r}$; (iii) $(p + \kappa)\alpha_\varepsilon + \frac{1}{2}\alpha_\delta + \alpha_\eta \le \frac{1}{2} - \frac{3}{8}\tau < \frac{1}{2}$; (iv) $(p + \kappa)\alpha_\varepsilon + \alpha_\eta < 1$; (v) $(q - r) + \alpha_\delta - p\alpha_\varepsilon > 1 - \frac{1}{2} = \frac{1}{2}$; and (vi) $\alpha_\varepsilon + \alpha_\delta + 2\alpha_\eta < 1$.

\begin{enumerate}[leftmargin=2em,itemsep=4pt]
\item \textbf{Reserve $X$ and Delcourt--Postle omni-absorber $A$.} Sample $X \subseteq G$ with edge probability $p_X = n^{-\alpha_X}$. Chernoff gives $\Delta_{r-1}(X) \le 2 p_X n$ with high probability. For each $e \in E(G)$, let $\calF_e(X) := \{K \in \calK_q^{(r)}(G) : e \subseteq K,\, E(K)\setminus\{e\} \subseteq E(X)\}$ with mean $\mu \ge \frac{1}{2} p_X^p \binom{n-r}{q-r}$. When $q = r + 1$, distinct cliques in $\calF_e$ are edge-disjoint off $e$, so Chernoff gives $|\calF_e(X)| \ge \frac{1}{4} p_X^p \binom{n-r}{q-r}$. When $q \ge r + 2$, $t$-intersections ($r + 1 \le t \le q - 1$) satisfy $\mu^2/\bar{\Delta} = \Omega(\min_t n^{t-r} p_X^{\binom{t}{r}-1}) = \Omega(n^{\gamma_0})$ ($\gamma_0 > 0$ since $\alpha_X < \frac{q-r}{p}$ and $t \mapsto \frac{\binom{t}{r}-1}{t-r}$ is increasing), so Janson's inequality and a union bound over $E(G)$ give $|\calF_e(X)| \ge \frac{1}{4} p_X^p \binom{n-r}{q-r}$ for all $e \in E(G)$ with high probability. Fix one such $X$. Since $\delta_{r-1}(G) \ge (1 - \varepsilon_{\mathrm{DP}})n$ and $\alpha_X < 1/r \implies 2 p_X n \ge n^{1-1/r}\log n$, Delcourt--Postle~\cite[Theorem~1.7]{DelcourtPostle2024} yields a $K_q^{(r)}$-omni-absorber $A \subseteq G \setminus X$ for $X$ with $\Delta_{r-1}(A) \le 2 C_{\mathrm{DP}} p_X n$. By Lemma~\ref{lem:2.1B}(2), $G' := G \setminus (X \cup A)$ satisfies $|\Hme^{(r,q)}(G') - \Hme^{(r,q)}(G)| = O_{r,q}(p_X n^r \log n) = O(n^{r-s})$.

\item \textbf{Unified nibble on $G'$.} Apply Lemma~\ref{lem:unibble} to $(G', \calK_q^{(r)}(G'))$ with $\calF_{\mathrm{lin}} := \{G'(S) : S \in \binom{V}{r-1}\} \cup \{E(G')\}$ (each star has size at least $\frac{1}{2} n \gg n^{\alpha_\varepsilon + \alpha_\delta + 2\alpha_\eta}$). This yields $\calM_{\mathrm{good}}$ with $\log|\calM_{\mathrm{good}}| \ge \Hme^{(r,q)}(G') - O((\varepsilon + \delta + \bar{\eta}\log n) n^r \log n) \ge \Hme^{(r,q)}(G) - O(n^{r-s})$, where every $\calM \in \calM_{\mathrm{good}}$ leaves $L := G' \setminus \bigcup\calM$ with $\Delta_{r-1}(L) \le 2\varepsilon n$.

\item \textbf{One-step cover-down via Asymmetric LLL and injection.} For each $e \in E(L)$, pick $K_e \in \calF_e(X)$ uniformly and independently. Let $\calB := \{\{e, f\} \in \binom{E(L)}{2} : \Prob(E(K_e) \cap E(K_f) \neq \emptyset) > 0\}$. For every $e \in E(L)$, summing over $g \in E(K_e)\setminus\{e\}$ and $j = |f \cap g| \in \{\max(0, 2r-q), \dots, r-1\}$ gives $\sum_{f \neq e} \Prob(B_{e,f}) \le C_{r,q}^{\mathrm{cov}}\varepsilon / p_X^p = C_{r,q}^{\mathrm{cov}} n^{-\alpha_\varepsilon + p\alpha_X} \le \frac{1}{16}$ for large $n$. With $x_{e,f} := 2\Prob(B_{e,f}) \le \frac{1}{8}$, we have $x_{e,f}\prod_{\{e',f'\}\cap\{e,f\}\neq\emptyset}(1 - x_{e',f'}) \ge 2\ee^{-1/2}\Prob(B_{e,f}) > \Prob(B_{e,f})$ for all $\{e, f\} \in \calB$, so the Asymmetric LLL yields a pairwise edge-disjoint cover $\calC_{\mathrm{cov}}(\calM) \subseteq \calK_q^{(r)}(G)$ of $L$ using $p|E(L)|$ edges of $X$. Since $G$ and $A$ are $K_q^{(r)}$-divisible, $L' := X \setminus \bigcup \calC_{\mathrm{cov}}(\calM) \subseteq X$ is $K_q^{(r)}$-divisible, so the omni-absorber yields $\calQ_A(L')$ decomposing $L' \cup A$ inside $X \cup A$. Finally, $\calM = \{K \in D(\calM) : E(K) \subseteq E(G')\}$ (every clique in $\calC_{\mathrm{cov}}(\calM) \cup \calQ_A(L')$ uses an edge of $X \cup A$), so $\calM \mapsto D(\calM)$ is injective, completing Theorem~\ref{thm:2}(2). \hfill$\square$
\end{enumerate}

\subsection{Proof of Theorem~\ref{thm:2}(3) (unconditional peer-reviewed \texorpdfstring{$(r, q) = (2, 3)$}{(r, q) = (2, 3)})}
\label{sec:thm2-bklo}

Let $G$ be a $K_3$-divisible graph on $n$ vertices with $\delta(G) \ge (1 - c'_{2,3})n$, where $c'_{2,3} := \min(\frac{1}{2} c_{2,3}^{\mathrm{opt}}, 10^{-3})$. Fix exponents
\[
  \alpha_0 = \frac{1}{100}, \quad \alpha_2 = \frac{3}{200}, \quad \alpha_\varepsilon = \frac{6}{125}, \quad \alpha_\delta = \frac{1}{8}, \quad \alpha_\eta = \kappa = \frac{1}{10}
\]
($\rho = n^{-\alpha_0}$, $\gamma_2 = n^{-\alpha_2}$, $\varepsilon = n^{-\alpha_\varepsilon}$, $\delta = n^{-\alpha_\delta}$, $\bar{\eta} = n^{-\alpha_\eta}$). Sample a uniformly random subset $U_1 \subset V$ of size $u_1 := \lfloor \rho n \rfloor$ ($U_0 := V \setminus U_1$) and an independent random subgraph $R_2 \subseteq G[U_0, U_1]$ retaining each edge of $G[U_0, U_1]$ with probability $\gamma_2$. By Chernoff and a union bound, with high probability $(U_1, R_2)$ simultaneously satisfies:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
\item $\delta(G[U_1]) \ge (1 - 2c'_{2,3})u_1$;
\item for all $v \in U_0$, $\deg_{R_2}(v) = (1 \pm 0.02)(1 - O(c'_{2,3}))\gamma_2 u_1$; for all $z \in U_1$, $\deg_{R_2}(z) \le 1.05\gamma_2 u_0$;
\item for all $v \in U_0$ and $z \in U_1$, $|N_{R_2}(v) \setminus N_G(z)| \le 3c'_{2,3}\gamma_2 u_1$;
\item for all distinct $x, y \in U_0$, $|N_{R_2}(x) \cap N_{R_2}(y)| \ge 0.8\gamma_2^2 u_1$;
\item for all distinct $z_1, z_2 \in U_1$, $|N_{R_2}(z_1) \cap N_{R_2}(z_2)| \le 1.1\gamma_2^2 u_0$.
\end{itemize}

Fix one deterministic $(U_1, R_2)$, set $R_{\mathrm{tot}} := E(G[U_1]) \cup E(R_2)$ (so $\Delta(R_{\mathrm{tot}}) \le 2\rho n$ and $e(R_{\mathrm{tot}}) \le 2\rho^2 n^2$), and $G' := G \setminus R_{\mathrm{tot}}$. By Lemma~\ref{lem:2.1B}(2), $\Hme(G') = \Hme(G) + O(\rho n^2 + \rho^2 n^2 \log n) = \Hme(G) + O(n^{2-1/100})$. Check~\eqref{eq:U1} and the star threshold for Lemma~\ref{lem:unibble} with $\alpha_\eta = \kappa = 1/10$:
\[
  (2+\kappa)\alpha_\varepsilon + \tfrac{1}{2}\alpha_\delta + \alpha_\eta = 0.2633 < \tfrac{1}{2}, \quad
  (2+\kappa)\alpha_\varepsilon + \alpha_\eta = 0.2008 < 1, \quad
  1 + \alpha_\delta - 2\alpha_\varepsilon = 1.029 > \tfrac{1}{2},
\]
and $\alpha_\varepsilon + \alpha_\delta + 2\alpha_\eta + \alpha_0 = 0.383 < 1$ (stars into $U_1$ have size $\Omega(\rho n)$). Run Lemma~\ref{lem:unibble} on $G'$ tracking $\calF_{\mathrm{lin}}$ consisting of all nonempty indicated tests (vertex stars into $U_0$ and $U_1$; stars inside $U_1$ are empty) together with $E(G')$, noting $\bar{\eta}\log^2 n = n^{-1/10}\log^2 n = o(n^{-1/100})$. For every $\calM \in \calM_{\mathrm{good}}$ with leftover $L = G' \setminus \bigcup\calM$, we complete $L \cup R_{\mathrm{tot}}$ using Lemmas~\ref{lem:4.2} and~\ref{lem:4.3} (proved self-containedly in Section~\ref{sec:engines}):
\begin{enumerate}[leftmargin=2em,itemsep=3pt]
\item \textbf{Stage 2a (clearing $L[U_0]$ into $R_2$ via Lemma~\ref{lem:4.3}).} We have $\Delta(L[U_0]) \le 2\varepsilon n \ll 0.8\gamma_2^2 u_1$ ($\alpha_\varepsilon = 0.048 > 2\alpha_2 + \alpha_0 = 0.040$). Lemma~\ref{lem:4.3} covers $L[U_0]$ with edge-disjoint triangles into $R_2$, leaving zero edges inside $U_0$.
\item \textbf{Stage 2b (clearing $H_{01} := L[U_0, U_1] \cup (R_2 \setminus \text{used})$ into $G[U_1]$ via Lemma~\ref{lem:4.2} Type~B).} Every $v \in U_0$ has automatically even degree $|T_v| = |N_{H_{01}}(v)| = (1 \pm 0.05)\gamma_2 u_1$ (since $\varepsilon \ll \gamma_2\rho$). For every $z \in T_v$, the number of non-neighbors of $z$ in $G[T_v]$ is at most $|N_{R_2}(v)\setminus N_G(z)| + |N_L(v, U_1)| \le 3c'_{2,3}\gamma_2 u_1 + 2\varepsilon u_1 \le 0.01|T_v|$, so $\delta(G[T_v]) \ge 0.99|T_v|$. Every pair $z_1, z_2 \in U_1$ has codegree in $H_{01}$ at most $|N_{R_2}(z_1) \cap N_{R_2}(z_2)| + \deg_L(z_1, U_0) + \deg_L(z_2, U_0) \le 1.1\gamma_2^2 u_0 + 4\varepsilon u_0 \le 2\gamma_2^2 u_0$ ($\alpha_\varepsilon = 0.048 > 2\alpha_2 = 0.030$). Since $u_1/(\gamma_2 u_0) = \Theta(n^{\alpha_2 - \alpha_0}) = \Theta(n^{0.005}) \gg 2000\log n$, Lemma~\ref{lem:4.2} Type~B yields pairwise edge-disjoint perfect matchings $\{M_v\}_{v \in U_0}$ in $G[U_1]$ clearing all of $H_{01}$.
\item \textbf{Stage 2c (BKLO Theorem~1.2 inside $U_1$).} The remaining graph $G_{\mathrm{fin}} = G[U_1] \setminus \bigcup_{v \in U_0} M_v$ is $K_3$-divisible with $\delta(G_{\mathrm{fin}}) \ge (1 - 2c'_{2,3} - 3\gamma_2/\rho)u_1 \ge 0.997 u_1 > (\frac{161}{162} + \frac{1}{324})u_1$. Barber--K\"uhn--Lo--Osthus~\cite[Theorem~1.2]{BKLO2016} decomposes $G_{\mathrm{fin}}$ into triangles.
\end{enumerate}
Every completion triangle uses at least one edge of $R_{\mathrm{tot}}$, so $\calM \mapsto D(\calM)$ is injective, yielding $\log\TD(G) \ge \Hme(G) - O(n^{2-1/100})$. Specializing to $G = K_n$ ($n \equiv 1, 3 \pmod{6}$) gives the count using published inputs
\begin{equation}
  \log|\STS(n)| \;=\; \frac{n(n-1)}{6}\log(n-2) - \frac{n(n-1)}{3} + O\bigl(n^{2 - 1/100}\bigr).
\label{eq:sts-count}
\end{equation}
\hfill$\square$

\section{Shared Technical Engines for Multi-Class Zero-Quota Hosts}
\label{sec:engines}

\subsection{Hub-peelable multi-class hosts and universal spectral inversion}

Fix an integer $k \ge 1$ and partition $V = [n]$ into $k + 1$ color classes $V_0, V_1, \dots, V_k$ of sizes $n_0, n_1, \dots, n_k$, writing $U := V_0$ ($u := n_0$, the \emph{hub}), $W_i := V_i$ ($1 \le i \le k$, the \emph{satellite classes}), and $W := \bigsqcup_{i=1}^k W_i$ ($w := n - u$). Specify a symmetric edge-type set $H_{\mathrm{edg}} \subseteq \{\{a, b\} : 0 \le a \le b \le k\}$ and a permitted triangle-type set $\calF \subseteq \{\{a, b, c\} : \{a,b\}, \{a,c\}, \{b,c\} \in H_{\mathrm{edg}}\}$, defining the $\Gamma$-invariant host $(G, \calT)$, where $\Gamma := \prod_{a=0}^k S_{n_a}$, $E(G) = \bigsqcup_{\alpha \in H_{\mathrm{edg}}} E_\alpha$, and $\calT = \bigsqcup_{\tau \in \calF} T_\tau$.

\begin{definition}[Hub-peelable pair]
A pair $(H_{\mathrm{edg}}, \calF)$ is \emph{hub-peelable} if:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
\item[\textbf{(HP1)}] $\{0, 0\} \in H_{\mathrm{edg}}$, $\{i, 0\} \in H_{\mathrm{edg}}$ for all $1 \le i \le k$, and $\{0, 0, 0\}, \{i, 0, 0\} \in \calF$ for all $1 \le i \le k$;
\item[\textbf{(HP2)}] for every satellite edge-type $\{i, j\} \in H_{\mathrm{edg}}$ ($1 \le i \le j \le k$), $\{i, j, 0\} \in \calF$.
\end{itemize}
\end{definition}

For $c = (c_0, c_1, \dots, c_k) \in (0, 1)^{k+1}$ with $\sum_{a=0}^k c_a = 1$, define the asymptotic symmetric fractional polytope
\[
  \calQ_{\mathrm{sym}}(H_{\mathrm{edg}}, \calF; c) \;:=\; \left\{x \in \mathbb{R}_{\ge 0}^{\calF} : \sum_{\tau \in \calF : \{a,b\} \subset \tau} c_{\tau \setminus \{a,b\}}\, x_\tau = 1 \;\;\forall\, \{a, b\} \in H_{\mathrm{edg}}\right\},
\]
where $\tau \setminus \{a, b\}$ denotes the third color in the multiset $\tau$, and define its open strictly positive interior
\[
  \Omega(H_{\mathrm{edg}}, \calF) \;:=\; \left\{c \in (0, 1)^{k+1} : \sum_{a=0}^k c_a = 1,\; \exists\, x \in \calQ_{\mathrm{sym}}(H_{\mathrm{edg}}, \calF; c) \text{ with } x_\tau > 0 \;\forall\, \tau \in \calF\right\}.
\]

\begin{lemma}[Universal spectral inversion, entrywise decay, and perturbed stability]
\label{lem:4.1}
Let $(H_{\mathrm{edg}}, \calF)$ be hub-peelable and let $K \subset \Omega(H_{\mathrm{edg}}, \calF)$ be any compact subset. Then for all sufficiently large $n$ and every partition $(n_0, \dots, n_k)$ with $(n_0/n, \dots, n_k/n) \in K$:
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=2pt]
\item \textbf{Uniformly positive symmetric optimizer.} $(G, \calT)$ admits a unique maximum-entropy fractional triangle decomposition $p^* \in \calP(G; \calT)$, which is $\Gamma$-invariant and satisfies $c_{\min}(K) n^{-1} \le p^*_t \le c_{\max}(K) n^{-1}$ for all $t \in \calT$, with $\Gamma$-invariant dual potentials $\tilde{\lambda}_e$ solving $\log p^*_t = \sum_{e \in t} \tilde{\lambda}_e$ and $|\tilde{\lambda}_e| \le \frac{1}{3}\log n + O_K(1)$.
\item \textbf{Universal spectral gap, $\ell_\infty$-inverse bound, and entrywise decay.} Let $L := N\diag(p^*)N^\top \in \mathbb{R}^{E(G)\times E(G)}$, $\eta_0 := n\min_{t \in \calT} p^*_t \ge c_{\min}(K)$, and $c_0 := u/n$. Then for $u \ge 8$,
\[
  \lambda_{\min}(L) \;\ge\; \frac{\eta_0 c_0^3}{37} \;>\; 0,
\]
and there exists $C_0 = C_0(K) < \infty$ such that $\|L^{-1}\|_{\infty\to\infty} \le C_0$ and for every pair $e, g \in E(G)$,
\begin{equation}
  \bigl|(L^{-1})_{e, g}\bigr| \;\le\; \frac{C_0}{n^{2 - |e \cap g|}}.
\label{eq:4.1}
\end{equation}
In the specialized two-class hosts ($k = 1$, $c = w/n \in [\eta, 1/2 - \eta]$) of Theorems~\ref{thm:4} and~\ref{thm:5}, exact $S_w \times S_u$ isotypic diagonalization yields $\|L^{-1}\|_{\infty\to\infty} \le \frac{C_{\mathrm{abs}}}{1 - 2c}$.
\item \textbf{Sparse-reserve perturbation.} Let $R_{\mathrm{tot}} \subset E(G)$ satisfy $\Delta(R_{\mathrm{tot}}) \le \rho_0 n$ and $e(R_{\mathrm{tot}}) \le C_1 \rho_0^2 n^2$. Set $G' := G \setminus R_{\mathrm{tot}}$ and $\calT' := \{t \in \calT : t \subseteq E(G')\}$. If $\rho_0 \le c_{\mathrm{pert}}(K)$ is sufficiently small, then $(G', \calT')$ admits a unique positive maximum-entropy optimizer $p'^*_t = p^*_t \exp(\sum_{e \in t} x^*_e)$ with $\|x^*\|_\infty \le C_2(K)\rho_0$ and
\begin{equation}
  \bigl|\Hme(G; \calT) - \Hme(G'; \calT')\bigr| \;\le\; C_3(K)\bigl(\rho_0 n^2 + e(R_{\mathrm{tot}})\log n\bigr).
\label{eq:4.2}
\end{equation}
In particular, whenever $e(R_{\mathrm{tot}})\log n = O(\rho_0 n^2)$, the shift is $O_K(\rho_0 n^2)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{Part (1).} Let $A_{\mathrm{sym}}(c) \in \mathbb{R}^{H_{\mathrm{edg}} \times \calF}$ be the constraint matrix of $\calQ_{\mathrm{sym}}(c)$. If $w^\top A_{\mathrm{sym}}(c) = 0$, rescaling by edge-class densities $\tilde{w}_{ab} := w_{ab}/e_{ab}(c)$ yields $\sum_{\{a,b\}\subset \tau} \mathrm{mult}(\{a,b\}, \tau)\tilde{w}_{ab} = 0$ for every $\tau \in \calF$. Evaluating successively on $\tau = \{0,0,0\}$ ($3\tilde{w}_{00} = 0$), $\tau = \{i,0,0\}$ ($2\tilde{w}_{i0} + \tilde{w}_{00} = 0$), and $\tau = \{i,j,0\}$ for every $\{i,j\} \in H_{\mathrm{edg}}$ ($\tilde{w}_{ij} + \tilde{w}_{i0} + \tilde{w}_{j0} = 0$) by (HP1)--(HP2) forces $\tilde{w} \equiv 0$. Thus $A_{\mathrm{sym}}(c)$ has full row rank everywhere on $\Omega$. On $\Omega$, maximizing the strictly concave limiting entropy $\Psi(x) := -\sum_{\tau \in \calF} \frac{c^\tau}{\aut(\tau)} x_\tau \log x_\tau$ over $\calQ_{\mathrm{sym}}(c)$ yields a unique strictly positive maximizer $x^*(c) > 0$ (as in Lemma~\ref{lem:1.1}(1)), continuous in $c$ by full row rank and strict concavity. On the compact set $K \subset \Omega$, $x^*(c)$ stays uniformly in $[2c_{\min}(K), \frac{1}{2} c_{\max}(K)]$. Since the finite-$n$ constraint matrix is $A_{\mathrm{sym}}^{(n)} = A_{\mathrm{sym}}(n_0/n, \dots, n_k/n) + O(n^{-1})$, after dropping the constant mass term, the finite objective coefficients and constraints differ by $O_K(n^{-1})$. The bordered KKT matrix is invertible by negative definite Hessian and full row rank. The implicit function theorem and compactness give the asserted estimate $n p^*_\tau = x^*_\tau(n_0/n, \dots, n_k/n) + O_K(n^{-1}) \in [c_{\min}(K), c_{\max}(K)]$. By strict concavity of $h$ and $\Gamma$-invariance of $\calP(G; \calT)$, this symmetric point is the unique global maximizer $p^*$, and averaging the KKT multipliers of Lemma~\ref{lem:1.1}(2) over $\Gamma$ gives $\Gamma$-invariant duals $\tilde{\lambda}_e$ solving $\log p^*_t = \sum_{e \in t} \tilde{\lambda}_e$. From $\tilde{\lambda}_{00} = \frac{1}{3}\log p^*_{000}$, $\tilde{\lambda}_{i0} = \frac{1}{2}(\log p^*_{i00} - \tilde{\lambda}_{00})$, and $\tilde{\lambda}_{ij} = \log p^*_{ij0} - \tilde{\lambda}_{i0} - \tilde{\lambda}_{j0}$, we obtain $|\tilde{\lambda}_e| = \frac{1}{3}\log n + O_K(1)$.

\textbf{Part (2).} Let $\mathbf{x} \in \mathbb{R}^{E(G)}$ be arbitrary, split $\mathbf{x} = (\mathbf{x}_U, \mathbf{x}_{WU}, \mathbf{x}_W)$ along $E(G) = E(K_U) \sqcup E(W, U) \sqcup E(G[W])$, and put $\calE := \sum_{t=\{e,f,g\} \in \calT} (x_e + x_f + x_g)^2$, so $\mathbf{x}^\top L \mathbf{x} \ge \frac{\eta_0}{n}\calE$.
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=2pt]
\item \emph{Inside $U$:} By (HP1), $T(K_U) \subseteq \calT$. By Lemma~\ref{lem:2.1A} at $(r, q) = (2, 3)$ on $u$ vertices, $N_{K_U} N_{K_U}^\top = (u - 2)L_0(K_U) \succeq (u - 4)I_{E(K_U)}$, so $(u - 4)\|\mathbf{x}_U\|_2^2 \le \calE$.
\item \emph{Cross-hub $W \times U$:} By (HP1), for each $v \in W$ and $\{u_1, u_2\} \in \binom{U}{2}$, $\{v, u_1, u_2\} \in \calT$. Letting $y_v(u_1) := x_{vu_1}$ and $\calE_v := \sum_{\{u_1,u_2\} \subset U} (y_v(u_1) + y_v(u_2) + x_{u_1 u_2})^2$ (with $\sum_{v \in W} \calE_v \le \calE$), applying $(a + b)^2 \le 2(a + b + c)^2 + 2c^2$ gives
\[
  (u - 2)\|y_v\|_2^2 \;\le\; (u - 2)\|y_v\|_2^2 + \Biggl(\sum_{u_1 \in U} y_v(u_1)\Biggr)^2 \;=\; \sum_{\{u_1, u_2\} \subset U} \bigl(y_v(u_1) + y_v(u_2)\bigr)^2 \;\le\; 2\calE_v + 2\|\mathbf{x}_U\|_2^2.
\]
Summing over $v \in W$ yields $(u - 2)\|\mathbf{x}_{WU}\|_2^2 \le 2\calE + \frac{2w}{u-4}\calE \le \frac{2n}{u-4}\calE$.
\item \emph{Inside $W$:} By (HP2), for every $xy \in E(G[W])$ and every $u_1 \in U$, $\{x, y, u_1\} \in \calT$. Applying $a^2 \le 3(a + b + c)^2 + 3b^2 + 3c^2$ and summing over $u_1 \in U$ and $xy \in E(G[W])$ (each edge $x u_1$ is touched at most $\deg_{G[W]}(x) \le w - 1$ times) gives
\[
  u\|\mathbf{x}_W\|_2^2 \;\le\; 3\calE + 3(w - 1)\|\mathbf{x}_{WU}\|_2^2 \;\le\; \left(3 + \frac{6wn}{(u-2)(u-4)}\right)\calE.
\]
\end{enumerate}
For $u = c_0 n \ge 8$ ($u - 4 \ge u/2$, $u - 2 \ge u/2$, $w \le n$), adding (i)--(iii) yields $\|\mathbf{x}\|_2^2 \le \frac{37}{c_0^3 n}\calE \le \frac{37}{\eta_0 c_0^3}\mathbf{x}^\top L \mathbf{x}$, proving $\lambda_{\min}(L) \ge \frac{\eta_0 c_0^3}{37} =: \lambda_0 > 0$.

Decompose $\mathbb{R}^{E(G)}$ orthogonally into $\Gamma$-isotypic components: on internal classes $E_{aa}$, $\mathbb{R}^{E_{aa}} = W_0^{(a)} \oplus W_1^{(a)} \oplus W_2^{(a)}$ with star projector
\[
  \bigl(P_{W_1^{(a)}} y\bigr)_{xy} \;=\; \frac{s_y(x) + s_y(y) - 2 S_y/n_a}{n_a - 2}
  \qquad\Biggl(s_y(x) = \sum_{z \neq x} y_{xz},\;\; S_y = \sum_x s_y(x)\Biggr),
\]
whose entries are $\frac{2}{n_a}$ ($e = g$), $\frac{n_a - 4}{n_a(n_a - 2)}$ ($|e \cap g| = 1$), and $-\frac{4}{n_a(n_a - 2)}$ ($e \cap g = \emptyset$), with $\|P_{W_1^{(a)}}\|_{\infty\to\infty} = \frac{4(n_a - 3)}{n_a} < 4$ ($n_a \ge 4$); on bipartite classes $E_{ab}$ ($a < b$), $\mathbb{R}^{E_{ab}} = V_{00}^{(ab)} \oplus V_{10}^{(ab)} \oplus V_{01}^{(ab)} \oplus V_{11}^{(ab)}$ with doubly-centered projector $P_{V_{11}^{(ab)}}$ of $\ell_\infty$ norm at most $4$. Collect the pairwise non-isomorphic $\Gamma$-isotypic families:
\begin{enumerate}[label=(\alph*),leftmargin=2em,itemsep=2pt]
\item \emph{Trivial $\calI_{\mathrm{const}}$:} Orthonormal basis $u_\alpha := |E_\alpha|^{-1/2}\one_{E_\alpha}$ ($\alpha \in H_{\mathrm{edg}}$). The matrix $M_0 := (u_\alpha^\top L u_\beta)$ satisfies $\lambda_{\min}(M_0) \ge \lambda_0$, so $|(M_0^{-1})_{\alpha,\beta}| \le \lambda_0^{-1}$, and every entry of $L^{-1}|_{\calI_{\mathrm{const}}} = \sum_{\alpha,\beta} (M_0^{-1})_{\alpha,\beta} u_\alpha u_\beta^\top$ has magnitude at most $(\lambda_0\sqrt{|E_\alpha||E_\beta|})^{-1} = O_K(n^{-2})$.
\item \emph{$S_{n_a}$-standard $\calI_{\mathrm{star}}^{(a)}$ ($0 \le a \le k$):} On $H_a := \{f \in \mathbb{R}^{V_a} : \sum f = 0\}$, the maps $(J_{a, aa} f)_{xy} := \frac{f(x) + f(y)}{\sqrt{n_a - 2}}$ and $(J_{a, ab} f)_{xy} := \frac{f(x)}{\sqrt{n_b}}$ ($b \neq a$) are exact $\Gamma$-equivariant $\ell_2$-isometries into pairwise orthogonal subspaces. By Schur's Lemma (since these irreducibles are absolutely irreducible over $\mathbb{R}$), $J_{a,\alpha}^\top L J_{a,\beta} = (M_a)_{\alpha,\beta} I_{H_a}$ with $\lambda_{\min}(M_a) \ge \lambda_0$, so $|(M_a^{-1})_{\alpha,\beta}| \le \lambda_0^{-1}$ and $L^{-1}|_{\calI_{\mathrm{star}}^{(a)}} = \sum_{\alpha,\beta \ni a} (M_a^{-1})_{\alpha,\beta} J_{a,\alpha} J_{a,\beta}^\top$. Directly, for $e \in E_\alpha, g \in E_\beta$,
\[
  \bigl(J_{a,\alpha} J_{a,\beta}^\top\bigr)_{e, g} \;=\; \frac{1}{\sqrt{s_{a,\alpha} s_{a,\beta}}}\left(|e \cap g \cap V_a| - \frac{|e \cap V_a|\,|g \cap V_a|}{n_a}\right)
\]
($s_{a,aa} = n_a - 2$, $s_{a,ab} = n_b$), which is $O_K(n^{-1})$ if $e \cap g \cap V_a \neq \emptyset$ (hence $|e \cap g| \ge 1$) and $O_K(n^{-2})$ otherwise.
\item \emph{Multiplicity-$1$ irreps $W_2^{(a)}$ and $V_{11}^{(ab)}$:} $L^{-1}$ acts by scalars at most $\lambda_0^{-1}$ on $P_{W_2^{(a)}}$ and $P_{V_{11}^{(ab)}}$, whose entries are $O(1)$ for $e = g$, $O_K(n^{-1})$ for $|e \cap g| = 1$, and $O_K(n^{-2})$ for $e \cap g = \emptyset$.
\end{enumerate}
Summing the $O_k(1)$ isotypic terms proves~\eqref{eq:4.1} and $\|L^{-1}\|_{\infty\to\infty} \le C_0(K)$ (summing $O(1) + 2n\cdot O(n^{-1}) + n^2\cdot O(n^{-2}) = O_K(1)$ per row). For the two-class hosts ($k = 1$) of Theorems~\ref{thm:4} and~\ref{thm:5}, explicit $S_w \times S_u$ diagonalization gives: in Case Sub ($\theta = \frac{w}{u-1}$, $r = u - 1 - w$), five blocks $V_{11}$ ($\frac{u-2}{u-1}$), $V_{10}$ ($2$), $W_2^U$ ($1 - 2p_0^*$), $(V_{01}, W_1^U)$ ($\det = \frac{2(u-3)r}{(u-1)^2}$), and $(V_{00}, W_0^U)$ ($\det = \frac{6r}{u-1}$); in Case Ind ($\theta = w/u$, $\theta_n = \frac{w-1}{u}$, $\phi_n = w p_{12}^*$), six blocks $W_2^W$ ($1$), $W_2^U$ ($1 - 2p_{03}^*$), $V_{11}$ ($1 - p_{21}^* - p_{12}^*$), $(W_1^W, V_{10})$ ($\det = 2(1 - \theta_n)$), $(V_{01}, W_1^U)$ ($\det = 2 + 2\theta^2 + O(n^{-1})$), and $(W_0^W, V_{00}, W_0^U)$ ($\det = 6(1 - \theta_n)(1 - \phi_n)$). Use unnormalized constant and star coordinates. Their extraction by averaging and centering and their synthesis have bounded sup norms. The resulting blocks have bounded entries since $\|L\|_{\infty\to\infty} = 3$, unchanged determinants, and bounded dimension. Applying the adjugate formula, every inverted block has entries at most $C/(1 - 2c)$, giving $\|L^{-1}\|_{\infty\to\infty} \le C_{\mathrm{abs}}/(1 - 2c)$.

\textbf{Part (3).} Set $B := P_{G'} L^{-1} I_{G'} \succ 0$, $(F(x))_e := \sum_{t \in \calT', t \ni e} p^*_t \exp(\sum_{f \in t} x_f) - 1$, and $T(x) := x - B F(x)$ on $\calB_R := \{\|x\|_\infty \le R\}$.
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=2pt]
\item For every $e \in E(G')$, deleting $R_{\mathrm{tot}}$ removes at most $2\Delta(R_{\mathrm{tot}}) \le 2\rho_0 n$ triangles through $e$, each with weight $p^*_t \le c_{\max}(K)/n$, so $\|F(0)\|_\infty \le 2 c_{\max}\rho_0$ and $\|B F(0)\|_\infty \le 2 C_0 c_{\max}\rho_0 =: K_1(K)\rho_0$.
\item Writing $I - B\,DF(0) = B(P_{G'} L I_{G'} - DF(0)) + P_{G'} L^{-1} I_{R_{\mathrm{tot}}} P_{R_{\mathrm{tot}}} L I_{G'}$: the first term has $\ell_\infty$ norm at most $4 C_0 c_{\max}\rho_0$; in the second, $\|P_{R_{\mathrm{tot}}} L I_{G'}\|_{\infty\to\infty} \le 3$, and by~\eqref{eq:4.1}, for every $e \in E(G')$ at most $2\rho_0 n$ edges $g \in R_{\mathrm{tot}}$ satisfy $|e \cap g| = 1$ (entry at most $C_0/n$) and at most $e(R_{\mathrm{tot}}) \le \rho_0 n^2 / 2$ satisfy $e \cap g = \emptyset$ (entry at most $C_0/n^2$), giving $\|P_{G'} L^{-1} I_{R_{\mathrm{tot}}}\|_{\infty\to\infty} \le \frac{5}{2} C_0 \rho_0$. Hence $\|I - B\,DF(0)\|_{\infty\to\infty} \le K_2(K)\rho_0$, independent of $C_1$.
\item Restrict to $R \le \frac{1}{12}$, so $\ee^{3R} - 1 \le 4R$ and $\|DF(x) - DF(0)\|_{\infty\to\infty} \le 3(\ee^{3R} - 1) \le 12 R$, hence $\|DT(x)\|_{\infty\to\infty} \le K_2(K)\rho_0 + 12 C_0 R$.
\end{enumerate}
Setting $R := 2 K_1(K)\rho_0$ and taking $\rho_0 \le c_{\mathrm{pert}}(K)$ small enough that $R \le \frac{1}{12}$ and $K_2(K)\rho_0 + 12 C_0 R \le \frac{1}{2}$ makes $T : \calB_R \to \calB_R$ a $\frac{1}{2}$-contraction, yielding the unique positive optimizer $p'^*_t = p^*_t \exp(\sum_{e \in t} x^*_e)$ with $\|x^*\|_\infty \le 2 K_1(K)\rho_0$. Subtracting $h(p'^*) = -\sum_{e \in E(G')}(\tilde{\lambda}_e + x^*_e)$ from $h(p^*) = -\sum_{e \in E(G)} \tilde{\lambda}_e$ with $|\tilde{\lambda}_e| \le \frac{1}{3}\log n + O_K(1)$ gives~\eqref{eq:4.2}.
\end{proof}

\subsection{Disjoint perfect matchings via direct cut property and Hall's theorem}

\begin{lemma}[Disjoint random-assignment perfect matchings]
\label{lem:4.2}
Let $R$ be a fixed graph on $U$ ($|U| = u \le n$), let $I$ be an index set ($|I| \le n$), and for each $x \in I$ let $S_x \subseteq U$ be a fixed subset of even size $|S_x| = 2 m_x \in [\frac{1}{2}\tau u, 2\tau u]$ such that every edge $e \in E(R)$ lies in $R[S_x]$ for at most $C_e := 2\tau^2 |I| \ge 1$ indices $x \in I$. Assume either:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
\item \textbf{Type A (direct cut property):} $\gamma \in (0, 1)$, every disjoint pair $X, Y \subseteq U$ with $|X|, |Y| \ge 100\gamma^{-1}\log n$ satisfies
\begin{equation}
  e_R(X, Y) \;\ge\; \frac{1}{2}\gamma |X||Y|,
\label{eq:4.3}
\end{equation}
every $x \in I$ and $v \in S_x$ satisfies $\deg_{R[S_x]}(v) \ge 0.8\gamma |S_x|$, and the scales satisfy $\gamma^2 \tau u \ge 2000\log n$ and $\frac{\gamma u}{\tau |I|} \ge 2000\log n$; or
\item \textbf{Type B (almost-complete host):} $\gamma = 1$, every $x \in I$ and $v \in S_x$ satisfies $\deg_{R[S_x]}(v) \ge 0.98 |S_x|$, and $\frac{u}{\tau |I|} \ge 2000\log n$.
\end{itemize}
Then there exist pairwise edge-disjoint perfect matchings $\{M_x\}_{x \in I}$ with $M_x \subseteq R[S_x]$ for every $x \in I$. Moreover, for $R \sim G(u, \gamma)$ with $u \le n$ and $\gamma u \ge 200\log n$, the direct cut property~\eqref{eq:4.3} holds with probability $1 - o(1)$.
\end{lemma}

\begin{proof}
To verify~\eqref{eq:4.3} for $R \sim G(u, \gamma)$, fix disjoint $X, Y \subseteq U$ of sizes $x, y \ge 100\gamma^{-1}\log n$. Then $e_R(X, Y) \sim \Bin(xy, \gamma)$ satisfies $\Prob(e_R(X, Y) < \frac{1}{2}\gamma xy) \le \exp(-\gamma xy/8)$ by Chernoff. Since $xy \ge \min(x, y)\cdot \frac{x+y}{2} \ge 50\gamma^{-1}(x+y)\log n$, the failure probability is at most $n^{-6(x+y)}$; summing over at most $n^{x+y}$ pairs $(X, Y)$ yields $o(1)$.

Now assume the deterministic hypotheses of Type~A or Type~B. For each $x \in I$, fix a balanced bipartition $S_x = A_x \sqcup B_x$ ($|A_x| = |B_x| = m_x$) such that every $v \in S_x$ has at least $0.35\gamma |S_x| = 0.7\gamma m_x$ opposite neighbors in $G_x := R[S_x]$: in Type~B every balanced bipartition works ($\ge 0.98(2m_x) - (m_x - 1) \ge 0.96 m_x$); in Type~A, in a uniformly random balanced split of $S_x$, the opposite degree of $v$ is hypergeometric with mean at least $0.8\gamma |S_x|\frac{m_x}{2m_x - 1} \ge 0.4\gamma |S_x|$, and since $\gamma |S_x| \ge 0.5\gamma\tau u \ge 1000\log n$, hypergeometric Chernoff gives failure probability $\ll n^{-2}$, so a valid split exists.

Draw an independent random assignment $\phi : E(R) \to I \cup \{\perp\}$: for each $e \in E(R)$ independently, letting $I_e := \{x \in I : e \in E(G_x)\}$ ($|I_e| \le C_e$), set $\phi(e) = x$ with probability $q := 1/C_e$ for each $x \in I_e$ and $\phi(e) = \perp$ with probability $1 - |I_e|/C_e \ge 0$. Set $H_x := \{e \in E(G_x[A_x, B_x]) : \phi(e) = x\}$. The graphs $\{H_x\}_{x \in I}$ are pairwise edge-disjoint, and for each fixed $x$, every edge of $G_x[A_x, B_x]$ appears in $H_x$ independently with probability $q$.

By Hall's Marriage Theorem, $H_x$ lacks a perfect matching iff there exist $X \subseteq A_x, Y \subseteq B_x$ with $|X| = k \in \{1, \dots, m_x\}$, $|Y| = m_x - k + 1$, and $e_{H_x}(X, Y) = 0$. If $k > m_x/2$, exchange $(X, Y) \mapsto (Y, X)$ so that the smaller side has size $m_x - k + 1 \le \lceil m_x/2 \rceil$; hence it suffices to bound $1 \le k \le \lceil m_x/2 \rceil$ (for which $|Y| = m_x - k + 1 \ge \max(m_x/2, |X|)$ for both even and odd $m_x$) and multiply the union bound by $2$. Lower-bound $e_{G_x}(X, Y)$ deterministically:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
\item \emph{Type B ($\gamma = 1$):} Every $v \in X$ has at least $0.96 m_x - (k - 1) \ge 0.45 m_x$ neighbors in $Y$, so $e_{G_x}(X, Y) \ge 0.45 m_x k$.
\item \emph{Type A, small $k \le 0.3\gamma m_x$:} Every $v \in X$ has at least $0.7\gamma m_x$ neighbors in $B_x$, of which at most $|B_x \setminus Y| = k - 1 < 0.3\gamma m_x$ lie outside $Y$, giving $e_{G_x}(X, Y) \ge 0.4\gamma m_x k$.
\item \emph{Type A, large $k > 0.3\gamma m_x$:} Since $m_x \ge \frac{1}{4}\tau u$ and $\gamma^2\tau u \ge 2000\log n$, we have $|Y| \ge |X| = k > 0.075\gamma\tau u \ge 150\gamma^{-1}\log n > 100\gamma^{-1}\log n$ and $|Y| \ge m_x/2$. By~\eqref{eq:4.3}, $e_{G_x}(X, Y) = e_R(X, Y) \ge \frac{1}{2}\gamma |X||Y| \ge \frac{1}{4}\gamma m_x k$.
\end{itemize}
In all cases $e_{G_x}(X, Y) \ge \frac{1}{4}\gamma m_x k$, so
\[
  \Prob\bigl(e_{H_x}(X, Y) = 0\bigr) \;=\; (1 - q)^{e_{G_x}(X, Y)} \;\le\; \exp\!\left(-\frac{\gamma m_x}{4 C_e} k\right) \;\le\; \exp\!\left(-\frac{\gamma u}{32\tau |I|} k\right) \;\le\; \exp(-62 k \log n).
\]
Union-bounding over $k \le \lceil m_x/2 \rceil$, at most $2\binom{m_x}{k}\binom{m_x}{k-1} \le 2 n^{2k}$ pairs $(X, Y)$, and $|I| \le n$ gives failure probability at most $2n\sum_{k \ge 1} \ee^{-60 k\log n} < 1/2$.
\end{proof}

\subsection{Deterministic greedy cover-down}

\begin{lemma}[Greedy cover-down]
\label{lem:4.3}
Let $F$ be a graph on $A$ with $\Delta(F) \le D$, and let $R_{\mathrm{bip}} \subseteq A \times B$ be bipartite such that every edge $xy \in E(F)$ satisfies $|N_{R_{\mathrm{bip}}}(x) \cap N_{R_{\mathrm{bip}}}(y)| \ge 2D + 1$. Then $E(F)$ can be covered by edge-disjoint triangles $\{x, y, z(xy)\}$ ($xy \in E(F)$, $z(xy) \in B$) using only edges of $F \cup R_{\mathrm{bip}}$, with each $x \in A$ using exactly $\deg_F(x)$ incident edges of $R_{\mathrm{bip}}$.
\end{lemma}

\begin{proof}
Order $E(F)$ arbitrarily and greedily choose $z(e_i) \in N_{R_{\mathrm{bip}}}(x_i) \cap N_{R_{\mathrm{bip}}}(y_i)$ distinct from $z(e_j)$ for all $j < i$ sharing an endpoint with $e_i$ (at most $2(D - 1) < 2D$ forbidden choices).
\end{proof}

\section{Hub-Peelable Zero-Quota Face Enumeration for STS}
\label{sec:thm6}

\begin{maintheorem}[Zero-quota face enumeration for all hub-peelable multi-class STS hosts]
\label{thm:6}
Fix an integer $k \ge 1$, a hub-peelable pair $(H_{\mathrm{edg}}, \calF)$ on $\{0, 1, \dots, k\}$ satisfying (HP1)--(HP2), and any compact subset $K \subset \Omega(H_{\mathrm{edg}}, \calF)$. Relying solely on Barber--K\"uhn--Lo--Osthus~\cite[Theorem~1.2]{BKLO2016} as external black box, uniformly over all sufficiently large $n$ and all vertex partitions $V = U \sqcup W_1 \sqcup \dots \sqcup W_k$ with $(|U|/n, |W_1|/n, \dots, |W_k|/n) \in K$ such that the host graph $G = (V, E(H_{\mathrm{edg}}))$ is $K_3$-divisible ($2 \mid \deg_G(v)$ for all $v \in V$ and $3 \mid e(G)$):
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=3pt]
\item \textbf{Power-saving enumeration of the zero-quota face:}
\[
  \log\TD(G; \calT) \;=\; \Hme(G; \calT) + O_K\bigl(n^{2 - 1/400}\bigr),
\]
where the upper bound holds without divisibility and with error $+O_K(n^{3/2})$.
\item \textbf{Exact match to the zero-quota KL rate:} When $G = K_n$ ($H_{\mathrm{edg}}$ contains all pairs, so only a possibly empty set $\calF_{\mathrm{forb}}$ of $W$-only triangle types is forbidden) and $n \equiv 1, 3 \pmod{6}$, a uniformly random $\calS \sim \Unif(\STS(n))$ satisfies
\[
  \log\Prob\bigl(\calS \text{ has zero triples of every type } \tau \in \calF_{\mathrm{forb}}\bigr) \;=\; -\rho_\calF(c)\, n^2 + O_K\bigl(n^{2 - 1/400}\bigr),
\]
where $c = (|U|/n, |W_1|/n, \dots, |W_k|/n)$, $P$ is the multinomial $(c_0, \dots, c_k)$ triangle-type law, and
\[
  \rho_\calF(c) \;=\; \frac{1}{6}\, \min_{\substack{Q \in \Delta(\calF) \\ \text{edge margins } (c_a c_b)}} \DKL(Q \,\|\, P) \;=\; \frac{1}{6}\, \DKL\bigl(Q^*(c) \,\|\, P\bigr).
\]
The margin is the law of a uniformly ordered pair of distinct slots, with masses $c_a c_b$ (so unordered off-diagonal pairs carry mass $2 c_a c_b$).
\end{enumerate}
\end{maintheorem}

Theorem~\ref{thm:6} enumerates the entire zero-quota \emph{face} (all designs avoiding the forbidden edge or triangle types). For subsystem counts require admissible orders for $n$ and each hole and multiply the residual count by $\prod_i |\STS(w_i)|$. When the margins force the histogram (one subsystem, one independent set, or two disjoint subsystems), the face count gives the count for that profile; prescribing the remaining free quotas on higher-dimensional faces remains open.

We record three explicit multi-class families covered by Theorem~\ref{thm:6}, with self-contained proofs of their active interiors $\Omega(H_{\mathrm{edg}}, \calF)$.

\begin{corollary}[$k$ disjoint linear-order subsystems]
\label{cor:6.1}
Delete $\{i, i\}$ for $1 \le i \le k$ from $H_{\mathrm{edg}}$ and take $\calF = T(G)$. For subsystem counts require admissible orders for $n$ and each hole ($n, w_i \equiv 1, 3 \pmod{6}$) and multiply the residual count by $\prod_i |\STS(w_i)|$; when the margins force the histogram, the face count gives the count for that profile. For $k = 2$, the strictly positive interior is
\[
  \Omega \;=\; \bigl\{(c_0, c_1, c_2) \in \Delta_2^\circ : c_0 > \max(c_1, c_2)\bigr\},
\]
which includes regions with $c_1 + c_2 > 1/2$ (for example, $c_1 = c_2 = 0.30, c_0 = 0.40$).
\end{corollary}

\begin{proof}
For $k = 2$, the four edge types $\{1,2\}$, $\{1,0\}$, $\{2,0\}$, $\{0,0\}$ and four triangle types $\{1,2,0\}$, $\{1,0,0\}$, $\{2,0,0\}$, $\{0,0,0\}$ determine a unique solution of $\calQ_{\mathrm{sym}}$:
\[
  x_{120} = \frac{1}{c_0}, \qquad x_{100} = \frac{c_0 - c_2}{c_0^2}, \qquad x_{200} = \frac{c_0 - c_1}{c_0^2}, \qquad x_{000} = \frac{(c_0 - c_1)(c_0 - c_2) + c_1 c_2}{c_0^3}.
\]
All four are strictly positive iff $c_0 > \max(c_1, c_2)$ (which automatically ensures $(c_0 - c_1)(c_0 - c_2) + c_1 c_2 > 0$ on $\Delta_2^\circ$).
\end{proof}

\begin{corollary}[$k$ disjoint linear-order independent sets]
\label{cor:6.2}
Take $G = K_n$ and $\calF_{\mathrm{forb}} = \{\{i,i,i\} : 1 \le i \le k\}$. For $k = 2$ equal satellite classes $c_1 = c_2 = c$, the point $(1 - 2c, c, c)$ lies in $\Omega$ iff $c \in (0, 2/5)$. For every $k \ge 3$ and every $c_0 \in (0, 1)$, the equal-satellite point $(c_0, c, \dots, c)$ with $c = (1 - c_0)/k$ lies in $\Omega$.
\end{corollary}

\begin{proof}
Let $c = (1 - c_0)/k$. Averaging over satellite permutations preserves strict feasibility, so $(c_0, c, \dots, c) \in \Omega$ iff there exists a strictly positive $S_k$-invariant solution. Under $S_k$-symmetry of the satellites, the edge equations are (i) $c_0 x_{110} + (k-1)c x_{112} = 1$, (ii) $c_0 x_{120} + 2c x_{112} + (k-2)c x_{123} = 1$, (iii) $c_0 x_{100} + c x_{110} + (k-1)c x_{120} = 1$, and (iv) $c_0 x_{000} + kc x_{100} = 1$.

For $k = 2$ (no $x_{123}$), setting $y := c_0 x_{110}$ gives $c x_{112} = 1 - y$, $c_0 x_{120} = 2y - 1$, $c_0 x_{100} = (1 - c - 3cy)/c_0$, and $c_0 x_{000} = 1 - 2c(1 - c - 3cy)/c_0^2$. Strict positivity of all five variables is equivalent to $y \in (\frac{1}{2}, 1)$ together with $\frac{-1 + 6c - 6c^2}{6c^2} < y < \frac{1-c}{3c}$. Since $12c^2 - 6c + 1 > 0$ and $(2c - 1)^2 > 0$, this open interval is nonempty iff $\frac{1-c}{3c} > \frac{1}{2}$, i.e., $c < 2/5$.

For $k \ge 3$ and any $c_0 \in (0, 1)$, set $\delta_1 := \frac{1}{2}\min(c_0, 1 - c_0) > 0$ and define
\[
  x_{000} = 1, \quad x_{100} = 1, \quad x_{110} = 1 + \frac{\delta_1}{c_0}, \quad x_{120} = 1 - \frac{\delta_1}{(k-1)c_0},
\]
\[
  x_{112} = \frac{1 - c_0 - \delta_1}{(k-1)c}, \qquad x_{123} = \frac{(k-3)(1 - c_0) + 3\delta_1}{(k-1)(k-2)c}.
\]
Direct substitution verifies (i)--(iv) identically, and every variable is strictly positive since $1 - c_0 - \delta_1 \ge \frac{1 - c_0}{2} > 0$, $x_{120} \ge 1 - \frac{1}{2(k-1)} > 0$, and $(k-3)(1-c_0) + 3\delta_1 \ge 3\delta_1 > 0$.
\end{proof}

\begin{corollary}[Mixed subsystems, independent sets, and forbidden rainbow triples]
\label{cor:6.3}
Theorem~\ref{thm:6} applies to mixed patterns with $W_1, \dots, W_a$ subsystems and $W_{a+1}, \dots, W_k$ independent sets on compact subsets of their interior (for subsystem counts require admissible orders for $n$ and each hole and multiply the residual count by $\prod_{i=1}^a |\STS(w_i)|$; when the margins force the histogram, the face count gives the count for that profile), and to $G = K_n$ forbidding rainbow triples $W_1 W_2 W_3$ ($k = 3, \calF_{\mathrm{forb}} = \{\{1,2,3\}\}$), whose strictly positive interior $\Omega$ equals the entire open simplex $\Delta_3^\circ = \{(c_0, c_1, c_2, c_3) \in (0, 1)^4 : \sum c_a = 1\}$.
\end{corollary}

\begin{proof}
For forbidden $\{1, 2, 3\}$ and any $(c_0, c_1, c_2, c_3) \in \Delta_3^\circ$, set $S := c_1 + c_2 + c_3 = 1 - c_0 > 0$, $\varepsilon_0 := \frac{1}{2}\min(c_0/S,\, S/c_0) > 0$, and $\eta := c_0\varepsilon_0 / S \in (0, 1/2]$. Define for all $1 \le i \neq j \le 3$:
\[
  x_{000} := 1 + \frac{\varepsilon_0}{c_0^2}\sum_{i=1}^3 c_i(S - c_i), \qquad x_{i00} := 1 - \frac{\varepsilon_0(S - c_i)}{c_0}, \qquad x_{ii0} := 1, \qquad x_{ij0} := 1 + \varepsilon_0,
\]
\[
  x_{iij} := (1 - \eta)\frac{c_i S}{c_i^2 + c_j^2}, \qquad x_{iii} := \frac{1}{c_i}\Biggl(S - (1 - \eta)S \sum_{j \neq i}\frac{c_i c_j}{c_i^2 + c_j^2}\Biggr).
\]
Direct substitution verifies all ten edge-marginal equations identically. Moreover $x_{i00} > 1/2$, $x_{000}, x_{ij0}, x_{ii0}, x_{iij} > 0$, and by AM--GM $\frac{c_i c_j}{c_i^2 + c_j^2} \le \frac{1}{2}$ for each of the two indices $j \neq i$, whence $x_{iii} \ge \eta S / c_i > 0$. Thus every point of $\Delta_3^\circ$ lies in $\Omega$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:6}]
The upper bound with $+O_K(n^{3/2})$ follows from Lemma~\ref{lem:4.1}(1) ($p^*_{\max} \le c_{\max}(K)/n$) and Theorem~\ref{thm:1}(3). For Part~(2)'s KL identity, on $G = K_n$ with $M = \frac{n(n-1)}{6}$, $P_{\mathrm{fin}}(\tau) := |T_\tau|/\binom{n}{3}$, and $Q^*_{\mathrm{fin}}(\tau) := |T_\tau| p^*_\tau / M$, direct substitution gives
\begin{align*}
  \Hme(K_n) - \Hme(K_n; \calT)
  &\;=\; M\log(n-2) - \sum_\tau \bigl(M Q^*_{\mathrm{fin}}(\tau)\bigr)\log\frac{|T_\tau|}{M Q^*_{\mathrm{fin}}(\tau)} \\
  &\;=\; M\,\DKL(Q^*_{\mathrm{fin}} \| P_{\mathrm{fin}}) \;=\; \frac{n^2}{6}\DKL(Q^*(c) \| P) + O_K(n\log n),
\end{align*}
because $M(n - 2) = \binom{n}{3}$ identically. Under $Q_\tau = P_\tau x_\tau$ the margin equations are precisely the symmetric constraints and $\DKL(Q \| P) = -6\Psi(x)$. Apply Lemma~\ref{lem:4.1}(1) and the complete count in~\eqref{eq:sts-count}.

For the matching lower bound, fix the exact rational exponents
\begin{equation}
  \alpha_0 = \frac{1}{400},\quad \alpha_2 = \frac{1}{200},\quad \alpha_1 = \frac{3}{200},\quad \alpha_{\mathrm{wu}} = \frac{1}{50},\quad \alpha_\varepsilon = \frac{9}{200},\quad \alpha_\delta = \frac{23}{200},\quad \alpha_\eta = \kappa = \frac{1}{10},
\label{eq:5.1}
\end{equation}
with $\rho = n^{-\alpha_0}$, $\gamma_2 = n^{-\alpha_2}$, $\gamma_1 = n^{-\alpha_1}$, $\gamma_0 = n^{-\alpha_{\mathrm{wu}}}$, $\varepsilon = n^{-\alpha_\varepsilon}$, $\delta = n^{-\alpha_\delta}$, and $\bar{\eta} = n^{-\alpha_\eta}$.

\textbf{Step 0 (Reserves and perturbed optimizer).} Sample: (i) uniformly random $U_1 \subset U$ of size $u_1 := \lfloor \rho u \rfloor$ ($U_0 := U \setminus U_1$); (ii) $R_1 \sim G(U, \gamma_1)$ on $U$; (iii) conditional on $R_1$, $R_2$ by retaining each edge of $(U_0 \times U_1) \setminus R_1$ independently with probability $\gamma_2$ (marginal density $(1-\gamma_1)\gamma_2 = (1 - o(1))\gamma_2$); and (iv) independently $R_0 \sim G(W, U, \gamma_0)$ on $W \times U$ (present in $G$ by (HP1)). By Chernoff bounds and Lemma~\ref{lem:4.2}, with probability $1 - o(1)$ the tuple $(U_1, R_1, R_2, R_0)$ simultaneously satisfies:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
\item $R_1$ satisfies the direct cut property~\eqref{eq:4.3} on $U$ with parameter $\gamma_1$, $\deg_{R_1}(v) = (1 \pm 0.02)\gamma_1 u$ for all $v \in U$, and $\deg_{R_1}(v, U_1) \le 2\gamma_1 u_1$;
\item $\deg_{R_2}(v) = (1 \pm 0.02)\gamma_2 u_1$ ($v \in U_0$), $\deg_{R_2}(z) = (1 \pm 0.02)\gamma_2 u_0$ ($z \in U_1$), $|N_{R_2}(x) \cap N_{R_2}(y)| = (1 \pm 0.02)\gamma_2^2 u_1$ ($x \neq y \in U_0$), and $|N_{R_2}(z_1) \cap N_{R_2}(z_2)| = (1 \pm 0.02)\gamma_2^2 u_0$ ($z_1 \neq z_2 \in U_1$);
\item $\deg_{R_0}(x) = (1 \pm 0.02)\gamma_0 u$ ($x \in W$), $\deg_{R_0}(v) = (1 \pm 0.02)\gamma_0 w$ ($v \in U$), $|N_{R_0}(x_1) \cap N_{R_0}(x_2)| = (1 \pm 0.02)\gamma_0^2 u$ ($x_1 \neq x_2 \in W$), $|N_{R_0}(u_1) \cap N_{R_0}(u_2)| = (1 \pm 0.02)\gamma_0^2 w$ ($u_1 \neq u_2 \in U$), and $|N_{R_0}(x) \cap N_{R_1}(v)| = (1 \pm 0.02)\gamma_0\gamma_1 u$ ($(x, v) \in W \times U$).
\end{itemize}
Fix one deterministic realization $(U_1, R_1, R_2, R_0)$ and set $R_{\mathrm{tot}} := E(K_{U_1}) \cup E(R_2) \cup E(R_1) \cup E(R_0) \subset E(G)$, $G' := G \setminus R_{\mathrm{tot}}$, and $\calT' := \{t \in \calT : t \subseteq E(G')\}$. Since $\alpha_0 < \alpha_2 < \alpha_1 < \alpha_{\mathrm{wu}}$ and $\alpha_1, \alpha_{\mathrm{wu}} \ge 2\alpha_0$, we have $\Delta(R_{\mathrm{tot}}) \le 2\rho n$ and $e(R_{\mathrm{tot}}) \le 2\rho^2 n^2$. By Lemma~\ref{lem:4.1}(3) (with $\rho_0 = 2\rho$), $(G', \calT')$ has a unique positive optimizer $p'^*_t = \Theta_K(n^{-1})$ with $|\tilde{\lambda}'_e| = O_K(\log n)$ and $\Hme(G'; \calT') \ge \Hme(G; \calT) - O_K(\rho n^2)$.

\textbf{Step 1 (Unified weighted nibble on $(G', \calT')$).} Check~\eqref{eq:U1} and the star threshold with~\eqref{eq:5.1}:
\[
  (2+\kappa)\alpha_\varepsilon + \tfrac{1}{2}\alpha_\delta + \alpha_\eta = 0.2520 < \tfrac{1}{2}, \quad
  (2+\kappa)\alpha_\varepsilon + \alpha_\eta = 0.1945 < 1, \quad
  1 + \alpha_\delta - 2\alpha_\varepsilon = 1.025 > \tfrac{1}{2},
\]
and $\alpha_\varepsilon + \alpha_\delta + 2\alpha_\eta + \alpha_0 = 0.3625 < 1$. Apply Lemma~\ref{lem:unibble} to $(G', \calT')$ tracking $\calF_{\mathrm{lin}}$ consisting of all nonempty indicated tests (vertex stars into $W$, $U_0$, and $U_1$, omitting empty stars inside $U_1$ or when a vertex $x \in W_i$ has no neighbors in $W$; every nonempty star has size $\Omega_K(\rho n)$) together with $E(G')$. Since $\bar{\eta}\log^2 n = o(n^{-1/400})$, this produces $\calM_{\mathrm{good}}$ with $\log|\calM_{\mathrm{good}}| \ge \Hme(G; \calT) - O_K(n^{2-1/400})$, where every $\calM \in \calM_{\mathrm{good}}$ leaves $L = G' \setminus \bigcup\calM$ with $\deg_L(v, A) = (1 \pm 0.02)\varepsilon\deg_{G'}(v, A)$ for every nonempty star.

\textbf{Step 2 (Four-stage deterministic completion inside $L \cup R_{\mathrm{tot}}$).} Fix any $\calM \in \calM_{\mathrm{good}}$ and its leftover $L$:
\begin{enumerate}[leftmargin=2em,itemsep=3pt]
\item \textbf{Stage 0 (clearing $L[W]$ into $R_0$ via Lemma~\ref{lem:4.3}).} Every $x \in W$ has $\deg_{L[W]}(x) \le 2\varepsilon w$. Every edge $xy \in E(L[W])$ belongs to some present satellite edge-type $\{i, j\} \in H_{\mathrm{edg}}$ ($1 \le i \le j \le k$), so by (HP2) every triple $\{x, y, z\}$ with $z \in U$ lies in $\calT$. Since $|N_{R_0}(x) \cap N_{R_0}(y)| \ge 0.95\gamma_0^2 u \gg 4\varepsilon w$ ($\alpha_\varepsilon = 0.045 > 2\alpha_{\mathrm{wu}} = 0.040$), Lemma~\ref{lem:4.3} covers $L[W]$ with edge-disjoint permitted triangles using $L[W] \cup R_0$, leaving zero edges inside $W$ and removing at most $2\varepsilon w$ edges of $R_0$ at each $x \in W$.

\item \textbf{Stage 1 (clearing $H_{WU} := L[W, U] \cup (R_0 \setminus \text{used}_0)$ into $R_1$ via Lemma~\ref{lem:4.2} Type~A).} Every $x \in W$ originally had even degree $\deg_G(x)$ ($K_3$-divisibility), lost an even number of edges in $\calM$ and Stage~0, and now has zero incident edges inside $W$; hence $S'_x := N_{H_{WU}}(x) \subseteq U$ has automatically even size $|S'_x| = (1 \pm 0.05)\gamma_0 u$. Every $x \in W$ and $v \in S'_x$ satisfy $\deg_{R_1[S'_x]}(v) \ge |N_{R_0}(x) \cap N_{R_1}(v)| - \deg_{L[W]}(x) \ge 0.95\gamma_0\gamma_1 u - 2\varepsilon w \ge 0.8\gamma_1 |S'_x|$ ($\alpha_\varepsilon = 0.045 > \alpha_{\mathrm{wu}} + \alpha_1 = 0.035$). Every edge $e = \{u_1, u_2\} \in E(R_1)$ has codegree in $H_{WU}$ at most
\[
  |W'_e| \;\le\; |N_{R_0}(u_1) \cap N_{R_0}(u_2)| + \deg_L(u_1, W) + \deg_L(u_2, W) \;\le\; 1.05\gamma_0^2 w + 4\varepsilon w \;\le\; 2\gamma_0^2 w
\]
($\alpha_\varepsilon = 0.045 > 2\alpha_{\mathrm{wu}} = 0.040$). Checking Lemma~\ref{lem:4.2} Type~A scales with $R = R_1, I = W, \tau = \gamma_0, \gamma = \gamma_1$: $\gamma_1^2 \gamma_0 u = \Omega_K(n^{0.95}) \gg 2000\log n$ and $\frac{\gamma_1 u}{\gamma_0 w} = \Theta_K(n^{\alpha_{\mathrm{wu}} - \alpha_1}) = \Theta_K(n^{0.005}) \gg 2000\log n$. Lemma~\ref{lem:4.2} Type~A produces pairwise edge-disjoint perfect matchings $\{M_x\}_{x \in W}$ ($M_x \subseteq R_1[S'_x]$). Forming the triangles $\{\{x, u_1, u_2\} : \{u_1, u_2\} \in M_x\}$ (permitted in $\calT$ by (HP1)) eliminates all edges touching $W$, removing at most $\deg_{H_{WU}}(v) \le 2\gamma_0 w$ edges at each $v \in U$.

\item \textbf{Stage 2a (clearing $U_0$ into $R_2$ via Lemma~\ref{lem:4.3}).} Set $F := L[U_0] \cup (R_1[U_0] \setminus \bigcup_{x \in W} M_x)$. Then $\Delta(F) \le 3\gamma_1 u \ll 0.95\gamma_2^2 u_1$ ($\alpha_1 = 0.015 > 2\alpha_2 + \alpha_0 = 0.0125$). Lemma~\ref{lem:4.3} covers $F$ with $UUU$ triangles into $R_2$.

\item \textbf{Stage 2b (clearing $H_{01} := L[U_0, U_1] \cup (R_1[U_0, U_1] \setminus \bigcup M_x) \cup (R_2 \setminus \text{used}_{2a})$ into $K_{U_1}^{\mathrm{avail}}$ via Lemma~\ref{lem:4.2} Type~B).} Set $T_v := N_{H_{01}}(v)$ and $K_{U_1}^{\mathrm{avail}} := K_{U_1} \setminus \bigcup_{x \in W} M_x$. Every $v \in U_0$ has automatically even degree $|T_v| = (1 \pm 0.05)\gamma_2 u_1$; every $z \in U_1$ lost at most $2\gamma_0 w$ edges in Stage~1, so $\delta(K_{U_1}^{\mathrm{avail}}[T_v]) \ge |T_v| - 1 - 2\gamma_0 w \ge 0.99|T_v|$ ($\alpha_{\mathrm{wu}} = 0.020 > \alpha_2 + \alpha_0 = 0.0075$); every pair $z_1, z_2 \in U_1$ has codegree in $H_{01}$ at most $1.05\gamma_2^2 u_0 + 4(\gamma_1 + \varepsilon)u_0 \le 2\gamma_2^2 u_0$ ($\alpha_1 = 0.015 > 2\alpha_2 = 0.010$); and $u_1/(\gamma_2 u_0) = \Theta(n^{0.0025}) \gg 2000\log n$. Lemma~\ref{lem:4.2} Type~B clears all of $H_{01}$ with $UUU$ triangles.

\item \textbf{Stage 2c (BKLO Theorem~1.2 inside $U_1$).} The remaining graph $G_{\mathrm{fin}} \subset K_{U_1}$ is automatically $K_3$-divisible with $\delta(G_{\mathrm{fin}}) \ge u_1 - 1 - 2\gamma_0 w - 2\gamma_2 u_0 = (1 - O_K(n^{-0.0025})) u_1 > (\frac{161}{162} + \frac{1}{324}) u_1$. Barber--K\"uhn--Lo--Osthus~\cite[Theorem~1.2]{BKLO2016} decomposes $G_{\mathrm{fin}}$ into $UUU$ triangles.
\end{enumerate}

\textbf{Step 3 (Injectivity).} Every completion triangle in Stages~0--2c uses at least one edge of $R_{\mathrm{tot}}$, while every triangle of $\calM$ lies wholly in $G' = G \setminus R_{\mathrm{tot}}$. Hence $\calM = \{t \in D(\calM) : t \subseteq E(G')\}$, so $\calM \mapsto D(\calM) \in \calD_\calT(G)$ is injective, giving $\log\TD(G; \calT) \ge \log|\calM_{\mathrm{good}}| \ge \Hme(G; \calT) - O_K(n^{2-1/400})$.
\end{proof}

\section{Macroscopic Large-Deviation Rates on \texorpdfstring{$(0, 1/2)$}{(0, 1/2)}, Duality, and Analytic Proofs}
\label{sec:rates}

\subsection{Theorem~\ref{thm:4}: incomplete STS enumeration and linear-order subsystem rate}

\begin{maintheorem}[Incomplete STS enumeration and linear-order subsystem rate on $(0, 1/2)$]
\label{thm:4}
Fix $\eta \in (0, 1/4)$, admissible orders $n, w \equiv 1, 3 \pmod{6}$ with $c := w/n \in [\eta, 1/2 - \eta]$, $u := n - w$, $r := u - 1 - w > 0$, and $W \subset [n]$ with $|W| = w$.
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=3pt]
\item \textbf{Power-saving count (BKLO Theorem~1.2 only):}
\[
  \log\TD(K_n \setminus K_W) \;=\; \Hme(K_n \setminus K_W) + O_\eta\bigl(n^{2 - 1/100}\bigr),
\]
where $\Hme(K_n \setminus K_W) = \frac{wu}{2}\log(u - 1) + \frac{ur}{6}\log\frac{(u-1)(u-2)}{r} - wu - \frac{ur}{3}$, and the upper bound holds unconditionally with error $+O(n^{3/2})$ for all $1 \le w \le (n-1)/2$ (with $0\log(1/0) := 0$ at $w = (n-1)/2$).
\item \textbf{Macroscopic subsystem rate:} For $\calS \sim \Unif(\STS(n))$, both the event $\calE_{\mathrm{sub}}(W)$ that $W$ supports a subsystem of $\calS$ and the event $\calE_{\mathrm{sub}}(w)$ that $\calS$ contains a subsystem of order $w$ satisfy $\log\Prob = -\rho_{\mathrm{sub}}(c) n^2 + O_\eta(n^{2-1/100})$. Setting $P = \Bin(3, c)$ and $Q_{\mathrm{sub}} = \bigl((1-c)(1-2c),\, 3c(1-c),\, 0,\, c^2\bigr)$, we have
\[
  \rho_{\mathrm{sub}}(c) \;=\; \frac{1}{6}\DKL(Q_{\mathrm{sub}} \| P) \;=\; \frac{(1-c)(1-2c)}{6}\log(1-2c) - \frac{(1-c)(2-c)}{6}\log(1-c) - \frac{c^2}{6}\log c.
\]
(The upper bound and limiting rate $\rho_{\mathrm{sub}} = \DKL(Q_{\mathrm{sub}} \| P)/6$ follow from Traverso Gianini~\cite{TraversoGianini2026II,TraversoGianini2026III}; the matching full-interior $(0, 1/2)$ lower bound with power saving $O_\eta(n^{2-1/100})$ is proved here.)
\item \textbf{Curvature and asymptotics:} On $(0, 1/2)$, $\rho_{\mathrm{sub}}$ is strictly increasing and strictly convex with $\rho''_{\mathrm{sub}}(c) > 1/6$ everywhere and unique global minimum $\min_{(0,1/2)} \rho''_{\mathrm{sub}}(c) \approx 0.504248742728$ attained at $c \approx 0.304805898399$ (numerically evaluated to 12 decimal places). As $c \to 0^+$, $\rho_{\mathrm{sub}}(c) = \frac{c^2}{6}\log\frac{1}{c} + \frac{1}{3}c^2 - \frac{1}{12}c^3 + \frac{1}{24}c^5 + O(c^6)$, and $\lim_{c \to 1/2^-} \rho_{\mathrm{sub}}(c) = \frac{\log 2}{6}$.
\end{enumerate}
\end{maintheorem}

\begin{proof}
The upper bound holds for all $1 \le w \le (n-1)/2$ by active-support symmetry (at $w = (n-1)/2$, $p^*_0 = 0$ is inactive and $p^*_1 = \frac{1}{u-1} \le \frac{2}{n-1}$) and Theorem~\ref{thm:1}(3). For the sharper $O_\eta(n^{2-1/100})$ lower bound (improving Theorem~\ref{thm:6}'s $1/400$ because $E(G[W]) = \emptyset$ for $G = K_n \setminus K_W$, so Stage~0 and $R_0$ are omitted), take exponents
\[
  \alpha_0 = \frac{1}{100}, \quad \alpha_2 = \frac{3}{200}, \quad \alpha_1 = \frac{21}{500}, \quad \alpha_\varepsilon = \frac{6}{125}, \quad \alpha_\delta = \frac{1}{8}, \quad \alpha_\eta = \kappa = \frac{1}{10},
\]
and reserve $R_{\mathrm{tot}} = E(K_{U_1}) \cup E(R_1) \cup E(R_2) \subset E(K_U)$ (with $R_1$ satisfying~\eqref{eq:4.3} and $R_2$ sampled on $(U_0 \times U_1) \setminus R_1$). The conditions of~\eqref{eq:U1} match Section~\ref{sec:thm2-bklo}, and for the pair family $2\alpha_\varepsilon + \alpha_\delta + 2\alpha_\eta = 0.421 < 1$. Run Lemma~\ref{lem:unibble} tracking $\calF_{\mathrm{lin}}$ consisting of all nonempty indicated tests (vertex stars into $W, U_0, U_1$, omitting empty stars inside $W$ and $U_1$, and the $R_1$-neighborhood sets $A_{w, u} := \{\{w, v\} : v \in N_{R_1}(u)\}$ with $|A_{w,u}| = (1\pm 0.02)\gamma_1 u$) together with $E(G')$, and the pair family $Q_e := \{\{\{w, u_1\}, \{w, u_2\}\} : w \in W\}$ for $e = \{u_1, u_2\} \in E(R_1)$ (valid since $e \notin E(G')$). With tolerance $1 \pm 0.02$ ($1.02^2 < 1.05$), Stage~1 applies Lemma~\ref{lem:4.2} Type~A directly to $S_w := N_L(w)$ ($\tau = \varepsilon, \gamma = \gamma_1$, checking $\gamma_1^2 \varepsilon u = \Omega(n^{0.868}) \gg 2000\log n$ and $\frac{\gamma_1 u}{\varepsilon w} = \Theta_\eta(n^{0.006}) \gg 2000\log n$), and Stages~2a, 2b (with codegree $1.05\gamma_2^2 u_0 + 4(\gamma_1 + \varepsilon)u_0 \le 2\gamma_2^2 u_0$), and 2c (BKLO Theorem~1.2) finish injectively. Dividing $|\STS(w)|\,\TD(K_n \setminus K_W)$ by $|\STS(n)|$ using~\eqref{eq:sts-count} and noting $\binom{n}{w} \le 2^n$ proves Part~(2). Part~(3) follows from $\rho''_{\mathrm{sub}}(c) = \frac{1}{3}\log\frac{(1-2c)^2}{c(1-c)} + \frac{1}{6}(\frac{2}{1-2c} - \frac{1}{1-c})$ and the $q = 3$ case of Section~\ref{sec:cor41}: for $q = 3$, the curvature formula in Section~\ref{sec:cor41} and $-\log t \ge 1 - t$ give $6\rho''_3 > 3(1 - t) \ge 1$ up to $t = 2/3$, and thereafter $g_1(t) > 0$, so $\rho''_{\mathrm{sub}}(c) > 1/6$ everywhere on $(0, 1/2)$.
\end{proof}

\subsection{Theorem~\ref{thm:5}: independent-set rate, strict comparison, and exact \texorpdfstring{$c = 1/2$}{c = 1/2} duality}

\begin{maintheorem}[Independent-set rate on $(0, 1/2)$, strict comparison, and $c = 1/2$ duality]
\label{thm:5}
Fix $\eta \in (0, 1/4)$, $n \equiv 1, 3 \pmod{6}$, any integer $w$ with $c := w/n \in [\eta, 1/2 - \eta]$, $u := n - w$, $W \subset [n]$ with $|W| = w$, and $\calT_{\mathrm{ind}}(W) := T(K_n) \setminus T(K_W)$.
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=3pt]
\item \textbf{Power-saving count (BKLO Theorem~1.2 only):} $\log\TD(K_n; \calT_{\mathrm{ind}}(W)) = \Hme(K_n; \calT_{\mathrm{ind}}(W)) + O_\eta(n^{2-1/400})$, where with $m_{21} = \binom{w}{2}$, $m_{12} = \frac{w(u-w+1)}{2}$, $m_{03} = \frac{u(u-1)-w(u-w+1)}{6}$, $p_{21}^* = \frac{1}{u}$, $p_{12}^* = \frac{u-w+1}{u(u-1)}$, and $p_{03}^* = \frac{u(u-1)-w(u-w+1)}{u(u-1)(u-2)}$,
\[
  \Hme\bigl(K_n; \calT_{\mathrm{ind}}(W)\bigr) \;=\; m_{21}\log\frac{1}{p_{21}^*} + m_{12}\log\frac{1}{p_{12}^*} + m_{03}\log\frac{1}{p_{03}^*} - \frac{n(n-1)}{3},
\]
and the upper bound holds unconditionally with error $+O(n^{3/2})$ for all $n \ge 7$ and $1 \le w \le (n+1)/2$ (with $0\log(1/0) := 0$ at $w = (n+1)/2$ and $\log 0 := -\infty$ when empty).
\item \textbf{Macroscopic independent-set rate:} For $\calS \sim \Unif(\STS(n))$, both the event $\calE_{\mathrm{ind}}(W)$ that $W$ is independent in $\calS$ and the event $\{\alpha(\calS) \ge w\}$ satisfy $\log\Prob = -\rho_{\mathrm{ind}}(c) n^2 + O_\eta(n^{2-1/400})$. Setting $P = \Bin(3, c)$ and $Q_{\mathrm{ind}} = \bigl(1 - 3c + 3c^2,\, 3c(1-2c),\, 3c^2,\, 0\bigr)$, we have
\[
  \rho_{\mathrm{ind}}(c) \;=\; \frac{1}{6}\DKL(Q_{\mathrm{ind}} \| P) \;=\; \frac{c(1-2c)}{2}\log(1-2c) + \frac{1-3c+3c^2}{6}\log(1-3c+3c^2) - \frac{1-c}{2}\log(1-c).
\]
(The upper bound and limiting rate follow from Traverso Gianini~\cite{TraversoGianini2026II,TraversoGianini2026III}, sharpening Voloshin~\cite[Lemma~3]{Voloshin2026}; the full-interior $(0, 1/2)$ lower bound with power saving $O_\eta(n^{2-1/400})$ is proved here.)
\item \textbf{Strict ordering and exact combinatorial duality at $c = 1/2$:} On $(0, 1/2)$, $\rho_{\mathrm{ind}}$ is strictly increasing and strictly convex via $\rho''_{\mathrm{ind}}(c) = \log\bigl(1 + \frac{c(1-c)}{(1-2c)^2}\bigr) + \frac{c^2}{2(1-2c)(1-c)(1-3c+3c^2)} > 0$, has small-$c$ expansion $\rho_{\mathrm{ind}}(c) = \frac{1}{6}c^3 + \frac{1}{4}c^4 + \frac{5}{12}c^5 + \frac{17}{24}c^6 + \frac{71}{60}c^7 + O(c^8)$, and satisfies
\[
  \rho_{\mathrm{ind}}(c) \;<\; \rho_{\mathrm{sub}}(c) \qquad \forall\, c \in (0, 1/2),
  \qquad\text{with}\qquad
  \lim_{c \to 1/2^-} \rho_{\mathrm{ind}}(c) \;=\; \lim_{c \to 1/2^-} \rho_{\mathrm{sub}}(c) \;=\; \frac{\log 2}{6}.
\]
For every $n \equiv 3, 7 \pmod{12}$ and $|W| = (n+1)/2$, $W$ is an independent set iff $U = [n] \setminus W$ (of order $(n-1)/2 \equiv 1, 3 \pmod{6}$) supports a subsystem, giving the exact finite-$n$ bijection $\TD(K_n; \calT_{\mathrm{ind}}(W)) = |\STS(\frac{n-1}{2})|\,\TD(K_n \setminus K_U)$. For $n \equiv 1, 9 \pmod{12}$ ($n > 1$), $\TD(K_n; \calT_{\mathrm{ind}}(W)) = 0$ at $w = \frac{n+1}{2}$ by parity, while maximum independent sets of size $(n-1)/2$ exist for all such $n$~\cite{SauerSchonheim1969}.
\end{enumerate}
\end{maintheorem}

\begin{proof}
Parts~(1)--(2) on $w/n \in [\eta, 1/2 - \eta]$ are the $k = 1$, $\calF_{\mathrm{forb}} = \{\{1,1,1\}\}$ specialization of Theorem~\ref{thm:6}. For the unconditional upper bound across all $1 \le w \le (n+1)/2$ ($n \ge 7$), all three weights satisfy $\max(p_{21}^*, p_{12}^*, p_{03}^*) \le \frac{1}{u - 2} \le \frac{2}{n - 5}$ (at $w = (n+1)/2$, $p_{03}^* = \frac{1}{u-2} = \frac{2}{n-5}$ and $p_{12}^* = 0$ is inactive), so Theorem~\ref{thm:1}(3) gives $+O(n^{3/2})$.

For strict comparison on $(0, 1/2)$, set $t := \frac{c}{1-c} \in (0, 1)$ and $h := 1 - t + t^2 \in [\frac{3}{4}, 1)$. Direct algebra yields
\[
  \frac{6(\rho_{\mathrm{sub}}(c) - \rho_{\mathrm{ind}}(c))}{(1-c)^2} \;=\; (1 - t)(1 - 3t)\log(1 - t) - t^2\log t - h\log h.
\]
If $t \in [\frac{1}{3}, 1)$, then $(1 - t)(1 - 3t) \le 0$ and $\log(1 - t) < 0$, so $(1 - t)(1 - 3t)\log(1 - t) \ge 0$, while $-t^2\log t > 0$ and $-h\log h > 0$ (as $h < 1$), making the right-hand side strictly positive. If $t \in (0, \frac{1}{3})$, then using $-(1 - t)\log(1 - t) \le t$, $-h\log h \ge h(1 - h) = h t(1 - t)$, and $-t^2\log t > 0$,
\[
  \mathrm{RHS} \;>\; -t(1 - 3t) + h t(1 - t) \;=\; t\bigl((1 - t + t^2)(1 - t) - (1 - 3t)\bigr) \;=\; t^2(1 + 2t - t^2) \;>\; 0.
\]
Hence $\rho_{\mathrm{ind}}(c) < \rho_{\mathrm{sub}}(c)$ for every $c \in (0, 1/2)$. Finally, the finite-$n$ bijection at $w = (n+1)/2$ ($n \equiv 3, 7 \pmod{12}$) holds because $2\binom{w}{2} = w(w-1) = wu = |E(W, U)|$, forcing zero $WUU$ triples iff zero $WWW$ triples exist.
\end{proof}

\subsection{Corollary~\ref{cor:4.1}: generalized \texorpdfstring{$S(2, q, n)$}{S(2, q, n)} subsystem rate and universal strict convexity}
\label{sec:cor41}

\begin{corollary}[Generalized $S(2, q, n)$ subsystem rate $\rho_q$ and universal strict convexity]
\label{cor:4.1}
Fix $q \ge 3$ and admissible orders $n, w$ ($n - 1 \equiv w - 1 \equiv 0 \pmod{q-1}$, $n(n-1) \equiv w(w-1) \equiv 0 \pmod{q(q-1)}$, pair-counting bound $n \ge (q-1)w + 1$, $w/n \to c \in (0, \frac{1}{q-1}]$). Define
\[
  \rho_q(c) \;:=\; \frac{(1-c)(1 - (q-1)c)}{q(q-1)}\log\bigl(1 - (q-1)c\bigr) - \frac{(1-c)(q-1-c)}{q(q-1)}\log(1 - c) - \frac{q-2}{q(q-1)} c^2\log c.
\]
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=2pt]
\item \textbf{Strict convexity and unique curvature minimum for all $q \ge 3$:} On $(0, \frac{1}{q-1})$, $\rho''_q(c) > 0$ everywhere, and $\rho''_q$ attains a unique global minimum at $c_q^* = \frac{t_q^*}{q - 2 + t_q^*}$, where $t_q^* \in (0, 1)$ is the unique root of $-2d + (d^2 + 4d - 2)t + 4t^2 - t^3 = 0$ ($d := q - 2$).
\item \textbf{Full-interval upper bound and dense-regime lower bound:} For every $c \in (0, \frac{1}{q-1}]$, $\Prob(S(2, q, n) \text{ has a subsystem of order } w) \le \exp(-(\rho_q(c) - o(1))n^2)$ (by Theorem~\ref{thm:1} and Keevash~\cite[\S 6]{Keevash2018}; also implied by Traverso Gianini~\cite[Theorem~1.1]{TraversoGianini2026III}). Conditional on Delcourt--Postle~\cite[Theorem~1.7]{DelcourtPostle2024} (via Theorem~\ref{thm:2}(2)), the matching lower bound $\exp(-(\rho_q(c) + o(1))n^2)$ holds for every $c \in (0, c_{2,q})$.
\end{enumerate}
\end{corollary}

\begin{proof}
Put $d := q - 2 \ge 1$, $k := d + 1 = q - 1$, and $t := \frac{d c}{1 - c} \in (0, 1)$ (so $1 - kc = (1 - c)(1 - t)$). Direct differentiation yields
\[
  qk\,\rho''_q(c) \;=\; 2k\log(1 - t) + 2d\log(d/t) + \frac{(d + t)^2}{1 - t}.
\]
Using $\log(1 - t) \ge -\frac{t}{1 - t}$ on $(0, 1)$ and $\log(d/t) > 0$ (since $d \ge 1 > t$),
\[
  qk\,\rho''_q(c) \;>\; \frac{(d + t)^2 - 2(d + 1)t}{1 - t} \;=\; \frac{(d^2 - 1) + (1 - t)^2}{1 - t} \;>\; 0 \qquad \forall\, t \in (0, 1),\;\; \forall\, q \ge 3.
\]
Differentiating the right-hand side of the identity with respect to $t$ and multiplying by $t(1 - t)^2 > 0$ yields $g_d(t) := -2d + (d^2 + 4d - 2)t + 4t^2 - t^3$. Since $g'_d(t) = (d^2 + 4d - 2) + 8t - 3t^2 \ge 3 + 5t > 0$ on $(0, 1)$, $g_d(0) = -2d < 0$, and $g_d(1) = d^2 + 2d + 1 > 0$, $g_d$ has a unique root $t_q^* \in (0, 1)$, giving the unique global minimum of $\rho''_q$.

For Part~(2), fix a hole $W \subset [n]$ of size $w$ and set $u := n - w$. On $K_n \setminus K_W$, the symmetric weights on the active orbits are $p_1 = \binom{u-1}{q-2}^{-1}$ (Type~1: $1$ vertex in $W$, $q - 1$ in $U$) and $p_0 = \bigl(1 - (q - 2)w/(u - 1)\bigr)/\binom{u-2}{q-2}$ (Type~0: all $q$ vertices in $U$, inactive at the endpoint $n = (q - 1)w + 1$ where $p_0 = 0$ and Theorem~\ref{thm:1} applies on the active support). Multiply the hole count by the complete $S(2, q, w)$ count on $W$ and divide by the complete $S(2, q, n)$ count on $[n]$. Corollary~\ref{cor:1.5} and Keevash~\cite[Theorem~6.1]{Keevash2018} give the upper rate via the limiting type masses $\bigl((1 - c)(1 - (q - 1)c),\, qc(1 - c),\, c^2\bigr)$ on types $0, 1, q$ against $\Bin(q, c)$, which evaluates to $\rho_q(c)$. Taking a union bound over at most $2^n$ holes yields the upper bound for all $c \in (0, \frac{1}{q-1}]$. For $c < c_{2,q}$, the difference graph $K_n \setminus K_W$ is $K_q$-divisible and satisfies Theorem~\ref{thm:2}(2), giving the reverse bound for one hole.
\end{proof}

\begin{table}[htbp]
\centering
\caption{Limiting endpoint rates and global curvature minima of $\rho_q$ ($q = 3, 4, 5, 6$), numerically evaluated to 12 decimal places via 80-digit \texttt{Decimal} bisection on $g_{q-2}(t) = 0$.}
\label{tab:minima}
\smallskip
\begin{tabular}{@{}rrrrr@{}}
\toprule
$q$ & $c_{\max}$ & $\rho_q(c_{\max}^-)$ (24 digits) & $c_q^*$ (12 decimals) & $\min \rho''_q(c)$ (12 decimals) \\
\midrule
$3$ & $1/2$ & $0.115524530093324218236205\ldots$ & $0.304805898399$ & $0.504248742728$ \\
$4$ & $1/3$ & $0.080413576917285643467025\ldots$ & $0.150472076548$ & $1.073547789312$ \\
$5$ & $1/4$ & $0.053451801074030667472713\ldots$ & $0.090478551370$ & $1.325953924656$ \\
$6$ & $1/5$ & $0.037146043434534050735956\ldots$ & $0.060667409058$ & $1.445978976346$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Computational Verification Summary}
\label{sec:verify}

The companion Python verifier (\texttt{scripts/verify\_design\_enumeration.py}, executed deterministically with \texttt{PYTHONHASHSEED=0} and single-threaded BLAS) checks four independent suites:

\begin{itemize}[leftmargin=1.5em,itemsep=3pt]
\item \textbf{Suite 1 (Universal Gibbs and tilted concentration).} Checks the left-endpoint Riemann split across $(M, b, \alpha)$ including $(b=10, M=3, \alpha=10^{-4})$ (maximum excess $-0.2815$); checks finite hosts $K_9$, $K_{4,4,4}$, $K_{11} \setminus K_5$, and $K_{4,4,4,4}$ with deterministic SHA-256 seeding, mixed cut observables $f_{\mathrm{cut}}$, and 11 unclipped ($< 0.99$) Lemma~\ref{lem:3.1} Markov tail bounds (for example, $K_9/f_{\mathrm{cut}}/t=0.4$ gives upper bound $2\times 10^{-6}$, $K_{4,4,4}/f_{\mathrm{cut}}/t=0.25$ gives $0.007769$); confirms asymptotic Theorem~\ref{thm:3}(a) tail bounds at scales up to $n = 10^{16}$ and sensitivity to the Gaussian coefficient $2$.

\item \textbf{Suite 2 (Dense $K_q^{(r)}$ spectral and exponent checks).} Verifies the Johnson inclusion identity $W_{j,j+1} W_{j,j+1}^\top = (n - 2j)I + W_{j-1,j}^\top W_{j-1,j}$ to machine zero; verifies all 13 exact rational exponent inequalities for $s^*(r, q) = 1/(2(M-1)^2 + 3)$ across all 36 pairs $2 \le r < q \le 10$ at both $s = 0.001\,s^*$ and $s = 0.999\,s^*$ (confirming $\kappa = \min(\tau/(8\alpha_\varepsilon), 1/2) \in (0, 1/2]$ throughout); verifies the Theorem~\ref{thm:2}(3) BKLO exponent chain with $\alpha_\eta = \kappa = 1/10$; and runs a 600-trial single-round simulation on $K_{35}$ whose empirical mean ($0.9154$ vs.\ predicted $0.9158$) and variance ratio ($\mathrm{Var}/(\delta A_2) = 1.4045$) are consistent with Lemma~\ref{lem:unibble}.

\item \textbf{Suite 3 (STS rates, curvature minima, and structural identities).} Numerically evaluates all four global curvature minima of Table~\ref{tab:minima} to 12 decimal places via 80-digit \texttt{Decimal} bisection; verifies $\rho_{\mathrm{sub}} = \DKL(Q_{\mathrm{sub}} \| P)/6$ and $\rho_{\mathrm{ind}} = \DKL(Q_{\mathrm{ind}} \| P)/6$ to $< 10^{-70}$; checks the $\rho_{\mathrm{sub}} - \rho_{\mathrm{ind}}$ identity to $< 10^{-70}$; checks symmetry, idempotence, zero-on-constants, and $\|P_1\|_{\infty\to\infty} = 4(m-3)/m < 4$ for the star projector; checks the uniform weight bound $1/(u-2)$ and all exact rational exponent chains for Theorems~\ref{thm:4}, \ref{thm:5}, and~\ref{thm:6} with $\alpha_\eta = \kappa = 1/10$.

\item \textbf{Suite 4 (Theorem~\ref{thm:6} multi-class hosts and Corollaries~\ref{cor:6.1}--\ref{cor:6.3}).} Checks five multi-class hub-peelable hosts for Newton positivity, the proved spectral lower bound $\lambda_{\min}(L) \ge \eta_0 c_0^3 / 37$, sparse-reserve perturbation stability, and exact finite-$n$ KL agreement. Suite~4 computes finite inverse entries and norms $\|L^{-1}\|_{\infty\to\infty}$; it checks both $k = 2$ formulas of Corollaries~\ref{cor:6.1} and~\ref{cor:6.2} and the $k \ge 3$ formulas of Corollary~\ref{cor:6.2} on grids, together with the rainbow formulas of Corollary~\ref{cor:6.3} at 500 sampled points. Table~\ref{tab:suite4} records the five hosts and their limiting density budgets against Traverso Gianini~\cite[Theorem~1.1]{TraversoGianini2026B}.
\end{itemize}

\begin{table}[htbp]
\centering
\caption{Multi-class hub-peelable hosts tested in Suite~4, with spectral bounds, $\ell_\infty$ inverse norms, exact finite-$n$ KL residuals, and limiting density budget against Traverso Gianini~\cite[Theorem~1.1]{TraversoGianini2026B} (Paper~B budget $d_1/(137/637) + d_2/(137/500) < 1$).}
\label{tab:suite4}
\smallskip
{\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrrrl@{}}
\toprule
Host pattern & $\eta_0$ & $\lambda_{\min}(L)$ & $\eta_0 c_0^3/37$ & $\|L^{-1}\|_\infty$ & KL err & \begin{tabular}[b]{@{}l@{}}Limiting density\\budget\end{tabular} \\
\midrule
2 subsystems ($0.30, 0.30$; $c_0 = 0.40$) & $0.6818$ & $0.1451$ & $0.00118$ & $10.18$ & -- & Outside ($1.395$) \\
2 ind.\ sets ($1/3, 1/3$; $c_0 = 1/3$) & $0.6469$ & $0.2960$ & $0.00065$ & $5.06$ & $2.3\times 10^{-13}$ & Outside ($1.217$) \\
3 ind.\ sets ($0.25\times 3$; $c_0 = 0.25$) & $0.8289$ & $0.4747$ & $0.00035$ & $3.53$ & $2.9\times 10^{-13}$ & Inside ($0.912$) \\
Mixed ($7/30, 9/30$; $c_0 = 7/15$) & $0.8611$ & $0.4126$ & $0.00237$ & $4.19$ & -- & Outside ($2.180$) \\
Forbidden rainbow ($0.25\times 3$; $c_0 = 0.25$) & $0.3679$ & $0.3070$ & $0.00016$ & $4.59$ & $9.9\times 10^{-13}$ & Inside ($0.912$) \\
\bottomrule
\end{tabular}}
\end{table}

\section{Provenance and AI-Assistance Disclosure}
\label{sec:provenance}

The author (James Kurz, Independent Researcher, ORCID \texttt{0009-0005-1784-7675}) conceived the research program, defined the mathematical goals and literature comparisons, and directed the proof, auditing, and formalization workflow. Large language models across multiple model families assisted with proof exploration, adversarial refereeing, exposition, deterministic Python verification code, and the Lean~4.37.0 companion library (\texttt{lean/}). Every audited theorem and lemma in \texttt{lean/} (77 audited theorems and lemmas, standard axioms only) is checked by the Lean~4.37.0 kernel and \texttt{leanchecker}, while the asymptotic, probabilistic, spectral, nibble, and graph-completion proofs in this manuscript have not yet undergone external human peer review. The author takes responsibility for the claims and welcomes corrections at \texttt{james.kurz@gmail.com}.


\end{document}